\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry V: The genus of agreement},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\definecolor{ink}{RGB}{22,46,80}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\V: The genus of agreement}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
For every integer $h\ge0$ we construct $2$ code loops with center and nucleus of order $2$ whose ribbon contractions agree precisely in genera $0,\ldots,h$. Our construction associates a loop to a graph. Agreement in genus $g$ is equivalent to equality of the complete weight enumerators of genus $g$ of the graph codes. We give finite tests and find $6$ loops of order $2^{25}$ first separated in genus $2$. For central kernels of prime order and abelian quotients, agreement descends to lower genera. Larger kernels allow any finite set containing $0$, with a sharp bound on the derived subgroups of the group factors.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{3.4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Can $2$ loops agree on the sphere and the torus, yet disagree in genus $2$? To test a finite Moufang loop $L$, label the ends of each edge of a trivalent graph $D$ by inverse elements of $L$. At each vertex require $(xy)z=1$ for the $3$ labels in cyclic order. Write $Z_L(D)$ for the number of such labelings.

Recall that a loop has a unit and each row and column of its table is a permutation. It is Moufang~\cite{Moufang} if
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. In the code loops of Griess~\cite{Griess} we have $(xy)z=\pm x(yz)$. The associator records this sign. The nucleus consists of the elements which associate with every pair.

Thickening the edges of $D$ into ribbons in the given cyclic orders and capping the boundary circles gives a surface of genus $g(D)$. We put
$$\mathcal G(L,L')=\{g\ge0: Z_L(D)=Z_{L'}(D)\ \text{for every connected }D\text{ with }g(D)=g\}$$
so $0$ tests the sphere, $1$ the torus and $2$ the surface with $2$ handles.

\begin{samepage}
\begin{theoremA}
For every integer $h\ge0$ there are $2$ nonassociative code loops of the same order with the same associator under a common labeling, satisfying
$$\mathcal G(L,L')=\{0,\ldots,h\},\qquad \mathbb C[L]\not\simeq\mathbb C[L']$$
so the first separation occurs in genus $h+1$. The center and nucleus of each loop consist of the $2$ central signs.
\end{theoremA}
\end{samepage}

For groups, Mulase and Yu~\cite{MulaseYu} relate the count to homomorphisms from the surface group. For loops the individual diagram matters. How can we test infinitely many diagrams on a single surface?

We use a simple graph $G$ to build a loop $L_G$, and a ribbon graph $D$ to test it. Each vertex of $G$ gives a block of $16$ signed octonion units, with $(ij)\ell=-i(j\ell)$. We identify the central signs. Edges change the commutation signs between blocks, preserving the associator. With $d$ blocks the order is $2^{3d+1}$.

On the torus the test is particularly simple. Color a subset of the vertices black. At each vertex record $2$ bits. Is the vertex black? Does it have an odd number of black neighbors? Count how many vertices have each of the $4$ possible answers. Doing this for all subsets gives a polynomial in $4$ variables.

For $g$ handles use $g$ subsets at once. If $M$ is the binary adjacency matrix, a single subset with indicator $a$ gives the word $(a,Ma)$ of the graph code. Write $E_G^{(g)}$ for the polynomial obtained by counting the $4^g$ possible columns of $g$ such words, with a variable for each column.

\begin{samepage}
\begin{theoremB}
For graphs on $d$ vertices and $g\ge1$ we have
$$g\in\mathcal G(L_G,L_{G'})\quad\Longleftrightarrow\quad E_G^{(g)}=E_{G'}^{(g)}$$
where the right side is equality of complete weight enumerators of genus $g$. If the graphs are nonisomorphic and agree through genus $h$, then
$$d\ge 2h+2,\qquad d!\ge\prod_{j=1}^h(1+4^j)$$
and for $d\le10$ genus $2$ already distinguishes all the graphs.
\end{theoremB}
\end{samepage}

Thus the genus in coding theory agrees with the genus of the surface. The difficult direction is to recover every coefficient from genuine diagrams. There is also a question about matrices. Write $b_{\min}$ for the least size of matrix entries in a unitary intertwining the products in input order. The odd product is the one on the summand where the central sign acts by $-1$.

\begin{samepage}
\begin{theoremC}
For every cutoff $h$ the pair in Theorem A can be chosen with
$$b_{\min}(\mathbb C[L],\mathbb C[L'])=b_{\min}(A,A')=2$$
for the full and odd algebras respectively. At $h=1$ there is a pair with
$$\#L=\#L'=2^{25},\qquad \mathcal G(L,L')=\{0,1\}$$
separated by a $6$-vertex diagram. Its $8$ blocks are minimal in the graph family.
\end{theoremC}
\end{samepage}

Thus the least matrix size alone cannot bound the first separating genus. We also obtain arbitrarily large families with a common associator and the same exact cutoff between any $2$ members.

Can agreement return once it has failed? Here the size of the central subgroup matters.

\begin{samepage}
\begin{theoremD}
Let $L,L'$ be finite Moufang loops with central subgroups of the same prime order and abelian quotients of the same order. Then
$$h\in\mathcal G(L,L')\quad\Longrightarrow\quad\{0,\ldots,h\}\subseteq\mathcal G(L,L')$$
for every $h\ge0$. Allowing larger kernels, we can realize
$$\mathcal G(L,L')=\{0\}\cup S$$
for any finite set $S$ of positive integers, with $L,L'$ nonassociative of the same order and with the same associator. We can even require exponent $3$.
\end{theoremD}
\end{samepage}

For instance, $S=\{2\}$ gives agreement on the sphere and in genus $2$, with disagreement on the torus. We use direct products with finite $p$-groups. For any prime $p$, among pairs of equal-order $p$-groups realizing $\{0\}\cup S$ we have the sharp bound
$$\max\{\#[G,G],\#[G',G']\}\ge p^{1+2\sum_{s\in S}s}$$
on the orders of the derived subgroups.

For fixed central kernel size we bound the number of agreeing genera after a gap. Each character of the kernel selects a Fourier sector. Agreement at one sufficiently high genus recovers the multiset of sector evaluations through any given lower genus.

The paper is organized as follows. Sections 1-2 introduce the loops, spin sums and codes. Sections 3-5 recover the graph and construct exact intervals of agreement. Sections 6-8 give the torus tests, the small examples and the matrix size. Sections 9-11 treat descent, prescribed genera and recovery of the Fourier sectors. Section 12 gives the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{From a graph to a code loop}\label{ex:graph}

We use the description of the octonions as a twisted group algebra over the binary $3$-space, due to Albuquerque and Majid~\cite{AM}. For a description using the field with $8$ elements, see Basak~\cite{Basak}. All binary expressions use $\mathbb F_2$. Let $U=\mathbb F_2^3$, $\ell(a)=a_1$, and define the normalized function
$$f_0(a,b)=\sum_{i\le j}a_i b_j+ a_1a_2b_3+a_1a_3b_2+a_2a_3b_1$$
whose diagonal is the indicator of $a\ne0$. Direct expansion gives $\delta f_0(a,b,c)=\det(a,b,c)$, where $\delta f(a,b,c)=f(a,b)+f(a+b,c)+f(b,c)+f(a,b+c)$. For a simple graph $G$ on $[d]=\{1,\ldots,d\}$, $d\ge1$, use $V=U^d$, $N=\#V=8^d$, and put
$$f_G(x,y)=\sum_{i=1}^d f_0(x_i,y_i)+\sum_{\substack{i<j\\ij\in E(G)}}\ell(x_i)\ell(y_j)$$
where $x_i$ denotes the entire $i$th triple. Define $L_G$ on $\mathbb F_2\times V$ by $(s,x)(t,y)=(s+t+f_G(x,y),x+y)$. The edge terms give a central twist between blocks, in the spirit of the constructions of Hsu~\cite{HsuC}.

\begin{samepage}
\begin{lemma}\label{ex:loop}
The loop $L_G$ is a code loop of order $2N$ with sign associator
$$A(x,y,z)=\sum_{i=1}^d\det(x_i,y_i,z_i),\qquad \operatorname{rad}A=\{0\}$$
independently of the graph. The center, nucleus and associator subloop of $L_G$ all equal $\mathbb F_2\times\{0\}$.
\end{lemma}
\end{samepage}

\begin{proof}
The last sum of the graph factor formula is bilinear, so its coboundary vanishes. Solving either division equation is immediate in the grade and then the sign. The $2$ reassociations from $(ab)(ca)$ to $(a(bc))a$ produce the signs $A(x+y,z,x)$ and $A(x,y,z)$ for grades $x,y,z$. These cancel by alternation, verifying the Moufang identity. The square function $P(x)=f_G(x,x)$ has second polar
$$C(x,y)=P(x+y)+P(x)+P(y)=f_G(x,y)+f_G(y,x)$$
as also follows by squaring a product in the associative subloop over the plane spanned by $x,y$. Its third polar is $A$ by expansion. These are the cubic data used by O'Brien and Vojt\v echovsk\'y~\cite{OV} in their classification. Chein and Goodaire~\cite{CG} study Moufang loops with a unique nonidentity square. For $x\ne0$, choose a component $x_i\ne0$ and take $y,z$ in that component completing it to a basis. Then $A(x,y,z)=1$. Thus exactly the central signs associate with all pairs, and the sign $-1$ occurs as an associator.
\end{proof}

The odd algebra $A_G$ has basis $e_x$ with multiplication $m(e_x,e_y)=(-1)^{f_G(x,y)}e_{x+y}$. In the full complex loop algebra the half-sum and half-difference of the $2$ basis elements of each grade give the decomposition
$$\mathbb C[L_G]\simeq\mathbb C[V]\oplus A_G$$
with zero products between the summands. The even summand lies in the nucleus of this algebra. Indeed the odd associators against $2$ fixed homogeneous inputs have distinct output grades as the remaining argument varies, so Lemma~\ref{ex:loop} gives odd nucleus $\mathbb C e_0$. More precisely the full nucleus is $\mathbb C[V]\oplus\mathbb C e_0$. Contractions of the full product therefore make sense without marking a sector.

For any $2$ graphs on $[d]$, define $F=f_G+f_{G'}$. This is bilinear. The signed translations on $\ell^2(V)$ satisfy
$$D_x\delta_y=(-1)^{F(x,y)}\delta_{x+y},\qquad D_xD_y=(-1)^{F(x,y)}D_{x+y}$$
so the unitary matrix with diagonal blocks $D_x$ carries $m_G$ to $m_{G'}$ with the coefficient product taken in input order. Explicitly, for $Ue_x=e_x\otimes D_x$ the equality is $U m_G=(m_{G^\prime}\otimes 1)U^{\boxtimes 2}$, where the coefficient of $e_x\otimes e_y$ in $U^{\boxtimes 2}(e_x\otimes e_y)$ is $D_xD_y$.

\section{Surface periods and spin sums}\label{ex:spin}

For an algebra of dimension $M$ with unit, use $B(x,y)=M^{-1}\operatorname{Tr}(L_{xy})$, where $L$ denotes left multiplication. In our full loop basis this pairs an element with its inverse, and on the odd algebra with its own normalization it is $B(e_x,e_y)=\mathbf 1_{x=y}(-1)^{P(x)}$. This follows by taking the trace of a graded translation. At each trivalent vertex place the cyclic tensor $B(m(x,y),z)$, and on every edge use the inverse pairing. Cyclicity follows because a nonzero entry requires the $3$ grades to sum to zero, where the associator vanishes. Denote the full and odd evaluations on a connected diagram $D$ by $Z_G(D)$ and $W_G(D)$. With $b=\#E(D)-\#V(D)+1$ one has
$$Z_G(D)=2^{b-1}\big(N^b+W_G(D)\big)$$
since on each summand the full pairing is half the intrinsic pairing, contributing $2^{\#E(D)-\#V(D)}$ after contraction. Connectedness requires a single sector throughout. The even evaluation counts the $N^b$ additive flows, obtained freely off a spanning tree and uniquely continued on it.

We say that $L,L'$ agree in genus $g$ if their full contractions coincide for every connected trivalent ribbon diagram of genus $g$. Denote the set of such genera by $\mathcal G(L,L')$. Here and throughout the diagrams are oriented by the cyclic orders at the vertices.

For a normalized binary factor $f$ and a flow $u$ assign a grade to each edge with zero sum at each vertex. For cyclic grades $a,b',c$ of a vertex the odd vertex contributes $(-1)^{f(a,b')+f(c,c)}$, and an edge $a$ contributes $(-1)^{f(a,a)}$. Let $\Phi_f(u)$ be the sum of these exponents. Thus $W_f(D)=\sum_u(-1)^{\Phi_f(u)}$ and the phase is additive in $f$.

For a group cocycle the phase can be computed on a system of surface generators. Turaev~\cite{Tur} relates the corresponding surface invariants to projective representations. The terms coupling distinct blocks in our construction are bilinear, so we apply this reduction to those terms separately.

A flow is a cocycle on the dual triangulation. Choose the usual $g$ pairs of surface generators, with $g$ the genus of $D$, and denote the periods of the cocycle along them by $s_i,t_i$. For a bilinear factor $F$ we claim
$$\Phi_F(u)=\sum_{i=1}^g\big(F(s_i,t_i)+F(t_i,s_i)\big)$$
where the 2 periods in each summand correspond to the same handle. To prove this identity, regard the scalar phase as a lifting obstruction. The central extension defined by $F$ is a group. Lift the directed edges of the dual to this group, lifting the reverse orientation by inversion. Each triangle then has a central sign as boundary product. The sum of these signs is precisely $\Phi_F$, because the $2$ signs on opposite orientations of each edge of grade $a$ differ by $F(a,a)$. Changing a chosen lift toggles the $2$ incident signs. Thus all the triangle products can be made trivial exactly when $\Phi_F=0$, by successively clearing vertices on a spanning tree of the original diagram.

This is equivalent to lifting the period homomorphism of the surface group. In one direction take products on closed paths. Conversely, choose tree paths $\gamma_v$ from a common root in the dual and lifts $h_v$ of their grade sums. For a lifted homomorphism $\rho$ use the edge label
$$h_v^{-1}\rho([\gamma_v e\gamma_w^{-1}])h_w,\qquad e:v\to w$$
which projects correctly and telescopes around each triangle. Arbitrary lifts of the surface generators satisfy the surface relation precisely when the sum of their commutator signs vanishes. This is the right side of the period formula. $2$ bits with the same zero set agree.

For a finite set of spins $S$, activities $w_s$ and a symmetric interaction matrix $J$ on $S$, write
$$\mathcal Z(G;w,J)=\sum_{\sigma:[d]\to S} \prod_v w_{\sigma(v)}\prod_{ij\in E(G)}J_{\sigma(i),\sigma(j)}$$
for the corresponding partition function. In the terminology of Freedman, Lov\'asz and Schrijver~\cite{FLS}, this is a weighted homomorphism count. It specializes the polynomial studied by Markstr\"om~\cite{Markstrom}.

\begin{samepage}
\begin{theorem}\label{ex:transfer}
For any diagram $D$ of genus $g$, put $S=\mathbb F_2^{2g}$ with its standard symplectic pairing $\langle\ ,\ \rangle$. Then
$$W_G(D)=\mathcal Z(G;w(D),J),\qquad J_{s,t}=(-1)^{\langle s,t\rangle}$$
where the activity $w_s(D)$ is the sum of $(-1)^{\Phi_{f_0}(u)}$ over all $U$-valued flows for which the scalar flow $\ell u$ has period vector $s$ in the chosen generator order.
\end{theorem}
\end{samepage}

\begin{proof}
The $d$ component flows vary independently. Their one-block phases sum to the local contribution. For an edge $ij$ of $G$, apply the period formula to $F(x,y)=\ell(x_i)\ell(y_j)$. Writing $s_i$ for the scalar period vector of the $i$th component gives
$$\Phi_{f_G}(u)=\sum_i\Phi_{f_0}(u_i)+\sum_{ij\in E(G)}\langle s_i,s_j\rangle$$
with the standard symplectic pairing. Group the flow sum by these vectors. The $d$ local sums factor, leaving the asserted interaction for each edge.
\end{proof}

\medskip
\noindent\textit{One polynomial for each genus.} In Theorem~\ref{ex:transfer} only the activities depend on the diagram. For $g\ge1$ we therefore keep the spin set $S=\mathbb F_2^{2g}$ and its interaction $J$, and regard
$$F_G^{(g)}(w)=\mathcal Z(G;w,J),\qquad w\in\mathbb C^S$$
as a homogeneous polynomial of degree $d$ in $4^g$ variables. This polynomial has a direct combinatorial meaning. Write the spins as $s=(a,b)$ with $a,b\in\mathbb F_2^g$ and $\langle(a,b),(a',b')\rangle=a\cdot b'+b\cdot a'$. Let $A_1,\ldots,A_g$ be subsets of $[d]$, not necessarily distinct. The type of a vertex $i$ with respect to these subsets is the pair $(a_i,c_i)$ in $\mathbb F_2^g\times\mathbb F_2^g$ given by
$$(a_i)_k={\bf1}_{i\in A_k},\qquad (c_i)_k=\#\{j\in A_k:ij\in E(G)\}\ \hbox{modulo}\ 2$$
so that $a_i$ records the position of $i$, and $c_i=\sum_{ij\in E(G)}a_j$ the parities of its numbers of neighbors.

\begin{samepage}
\begin{proposition}\label{gen:types}
For every simple graph $G$ on $[d]$ and every $g\ge1$ we have
$$F_G^{(g)}(w)=\sum_{A_1,\ldots,A_g\subset[d]}\ \prod_{i=1}^d\widehat w(a_i,c_i),\qquad \widehat w(a,c)=\sum_{b\in\mathbb F_2^g}(-1)^{b\cdot c}\,w(a,b)$$
where $(a_i,c_i)$ is the type of $i$. In particular $F_G^{(g)}=F_{G'}^{(g)}$ holds precisely when, for each prescribed number of vertices of each type, the graphs $G$ and $G'$ have the same number of ordered lists of $g$ subsets with these numbers.
\end{proposition}
\end{samepage}

\begin{proof}
Let vertex $i$ have spin $(a_i,b_i)$. The exponent of the total sign is
$$\sum_{ij\in E(G)}(a_i\cdot b_j+b_i\cdot a_j)=\sum_{i=1}^db_i\cdot\sum_{ij\in E(G)}a_j=\sum_{i=1}^db_i\cdot c_i$$
so for fixed $a_1,\ldots,a_d$ the sums over $b_1,\ldots,b_d$ separate, which gives the formula. Since $w\to\widehat w$ is an invertible linear map of $\mathbb C^S$, we can compare coefficients in the variables $\widehat w(a,c)$. The coefficient of a monomial counts the ordered lists with the corresponding numbers of vertices of each type.
\end{proof}

For $g=1$ we just look at all subsets $A\subset[d]$, and record the size of $A$, the number of vertices having an odd number of neighbors in $A$, and how many of these vertices belong to $A$.

\begin{center}
\begin{tikzpicture}[every node/.style={font=\small}]
\coordinate (1) at (0,0); \coordinate (2) at (1.5,0); \coordinate (3) at (3,0);
\coordinate (4) at (0,1.3); \coordinate (5) at (1.5,1.3); \coordinate (6) at (3,1.3);
\draw[ink] (1)--(2)--(3)--(6)--(5)--(4)--(1) (2)--(5) (1)--(5);
\foreach \a in {3,4,6}{\draw[ink,fill=white] (\a) circle (2.3pt);}
\foreach \a in {1,5,2}{\draw[ink,fill=ink] (\a) circle (2.3pt);}
\foreach \a in {3,6}{\draw[linkred,thick] (\a) circle (5pt);}
\node[anchor=west] at (4.1,1.15) {$A=\{1,2,5\}$, filled vertices};
\node[anchor=west] at (4.1,.65) {vertex $4$ has $2$ neighbors in $A$};
\node[anchor=west] at (4.1,.15) {$3$ and $6$ circled, with an odd number of neighbors in $A$};
\node[below=4pt] at (1) {$1$}; \node[below=4pt] at (2) {$2$}; \node[below=4pt] at (3) {$3$};
\node[above=4pt] at (4) {$4$}; \node[above=4pt] at (5) {$5$}; \node[above=4pt] at (6) {$6$};
\end{tikzpicture}
\par\smallskip
{\footnotesize A subset of the vertices for $g=1$. The $3$ vertices of $A$ have type $(1,0)$, the vertices $3,6$ have type $(0,1)$, and $4$ has type $(0,0)$.}
\end{center}

Singletons give the degree distribution, hence the number of edges. Let $M$ be the adjacency matrix over $\mathbb F_2$. The graph code and its complete weight enumerator of genus $g$ are
$$C_G=\{(a,Ma):a\in\mathbb F_2^d\},\qquad E_G^{(g)}(X)=\sum_{A_1,\ldots,A_g\subset[d]}\prod_{i=1}^d X_{a_i c_i}$$
where the $g$ words form the rows. The letter in column $i$ is the pair of vectors $(a_i,c_i)\in\mathbb F_2^g\times\mathbb F_2^g$. Thus $F_G^{(g)}(w)=E_G^{(g)}(\widehat w)$. At $g=2$ this reduces the sum over $16^d$ spins to one over $4^d$ pairs of subsets.

Identify $\mathbb F_2^2$ linearly with $\mathbb F_4$ over $\mathbb F_2$. The trace symplectic pairing of $2$ words is $a^tMb+(Ma)^tb=0$ since $M=M^t$. The binary dimension is $d$, so the code is self-dual. Danielsen and Parker~\cite{DP} explain how such additive codes arise from graphs up to equivalence. Here the $4$ letters are fixed, so we retain the entire enumerator. For the connection between genus and Siegel modular forms see Runge~\cite{Ru} and Nebe, Rains and Sloane~\cite{NRS}.

\section{A parity construction with terminals}

Andr\'en and Markstr\"om~\cite{Andren} give nonisomorphic graphs with the same bivariate Ising polynomial. Here we want agreement for all interactions on a prescribed number of spins. We encode a choice of parity in a matching. Compare the use of parity in the graph identification problem of Cai, F\"urer and Immerman~\cite{CFI}.

Markstr\"om~\cite{Markstrom} conjectured that every fixed number of states admits collisions of the full homomorphism polynomial. Wang~\cite{Wa} proved this and a strict hierarchy by state number. We use the same alternating group symmetry on the terminals. Wang encodes position $i$ by $i$ internally disjoint paths of length $2$. Here we use one such path with $i$ leaves at its midpoint, and join the copies by a matching. Our interaction matrix is fixed by the surface.

Fix $m\ge5$. Form a graph $R_m$ with $m$ terminals $t_1,\ldots,t_m$. For every even permutation $\pi$ of $[m]$ add a vertex $p_\pi$. For every $i$ add a path of length $2$ from $p_\pi$ to $t_{\pi(i)}$ with a fresh middle vertex $z_{\pi,i}$, and attach $i$ leaves to $z_{\pi,i}$. Make $2$ disjoint copies and add the matching from $t_i$ on the left to $t_{\tau(i)}$ on the right. Write $G_\tau$ for the resulting simple connected graph.

\begin{samepage}
\begin{proposition}\label{ex:gadget}
For $m\ge5$ the $2$ matchings give
$$G_1\not\simeq G_{(12)},\qquad \mathcal Z(G_1;w,J)=\mathcal Z(G_{(12)};w,J)\quad(\#S<m)$$
for every symmetric interaction $J$ and every choice of activities $w$ on the spin set $S$.
\end{proposition}
\end{samepage}

\begin{proof}
The terminals are precisely the vertices of degree greater than $m+2$, since each has degree $m!/2+1$. The edges between terminals identify the matching, whose removal gives the $2$ connected copies of $R_m$. Inside each copy the $p_\pi$ are the nonterminal nonleaf vertices with no leaf neighbors. The number of leaf neighbors distinguishes the positions $i$ at every $p_\pi$. A permutation $\alpha$ of terminals induced by an automorphism must send $p_\pi$ to $p_{\alpha\pi}$. It follows that $\alpha$ is even, and conversely every even $\alpha$ extends. Thus any isomorphism of the joined graphs preserves the parity of the matching, even if it interchanges the $2$ copies and inverts the matching.

For a prescribed ordered list of terminal spins, sum all weights within a copy, including the terminal activities. The resulting function is invariant under the alternating group. If fewer than $m$ spins are available, every terminal list has a repeated entry and an odd permutation fixing it. Thus for every terminal list $\sigma$ we have
$$A_m\cdot\sigma=S_m\cdot\sigma$$
so invariance under the alternating group implies symmetry. In the sum gluing the $2$ copies, permute the terminal list on the right by $\tau$ to remove $\tau$ from the matching contributions.
\end{proof}

\section{Recovery and the genus of a code}\label{sec:recovery}

The theorem of Lov\'asz~\cite{Lov} recovers a graph from homomorphism counts into it. We extract counts of injective maps directly from contractions of the product tensor. In this first argument arbitrary permutations of tensor legs are allowed. They need not preserve the genus of a drawing. All transposes $t$ use the intrinsic complex bilinear form $B$ of the odd algebra and its tensor powers. The flip is denoted by $F$.

\begin{samepage}
\begin{theorem}\label{ex:recover}
For simple graphs $G,G'$ on $[d]$ we have
$$G\simeq G'\quad\Longleftrightarrow\quad\mathbb C[L_G]\simeq\mathbb C[L_{G'}]\quad\Longleftrightarrow\quad A_G\simeq A_{G'}$$
and each of these conditions is equivalent to
$$Z_G(D)=Z_{G'}(D)$$
for every connected diagram $D$ of arbitrary genus.
\end{theorem}
\end{samepage}

\begin{proof}
A graph isomorphism permutes the triples. The factors then differ by a sum of terms $\ell(x_i)\ell(y_j)+\ell(x_j)\ell(y_i)$ for reversed edge orders. Each is the coboundary of the function $q(x)=\ell(x_i)\ell(x_j)$. Correcting the basis signs gives both algebra isomorphisms. Each isomorphism preserves its intrinsic contractions, and the even and odd sector formula passes between full and odd evaluations. We now recover the graph from all odd evaluations in $3$ steps.

\smallskip
\noindent\emph{Step 1. Recover the one-position space.} Write $m_L=m(m\otimes1)$, $m_R=m(1\otimes m)$ and let $\rho$ reverse $3$ legs. The intrinsic operator $T=m_L(m_L\rho)^t$ satisfies
$$T e_x=64^d4^{-k}e_x,\qquad k=\#\{i:x_i\ne0\}$$
where $k$ counts the nonzero blocks of $x$. Indeed $(m_L\rho)^t$ is the ordinary matrix transpose of $m_R$ in the signed basis. For inputs $a,b,c$ and output $x=a+b+c$ the bilinear transpose contributes the sign exponent $P(x)+P(a)+P(b)+P(c)=C(a,b+c)+C(b,c)$, which turns the reversed left bracketing into the right bracketing. Thus the diagonal entry of $T$ is $\sum_{a,b}(-1)^{A(a,b,x)}$. In each block the sum is $64$ at zero and $16$ elsewhere, since for $x_i\ne0$ exactly $2$ choices of $a_i$ annihilate the linear functional in $b_i$.

The spectral projection $P_1$ at $64^d/4$ is a polynomial in $T$ by interpolation on the $d+1$ distinct values. Write its image as $W=\bigoplus_i W_i$ with $W_i$ spanned by the $7$ nonzero labels of block $i$. On $W$ the form $b=-B$ is the ordinary dot product.

\smallskip
\noindent\emph{Step 2. Detect equality of blocks without choosing the blocks.} Put $\beta=P_1m|_{W\otimes W}$. On distinct blocks it is zero. Within one block it is alternating and
$$b(\beta(x,y),\beta(x,y))=b(x,x)b(y,y)-b(x,y)^2$$
for $x,y$ in the same block. To see this directly, multiplication on the left by a nonzero basis label of one block is a signed permutation with square $-1$, hence skew-symmetric for the ordinary dot product on the $8$ coordinates. For $2$ distinct nonzero labels these matrices anticommute because their associator signs on a third input agree after swapping them and their products have opposite signs. The transpose times the matrix of left multiplication by $x\in W_i$ is therefore $b(x,x)$ times the identity. Remove the scalar part $-b(x,y)$ of the product to obtain the identity.

Set $H(x,y,z,w)=b(\beta(x,y),\beta(z,w))$. Define $S$ by
$$b^{\otimes 2}(S(x\otimes y),z\otimes w) =H(x,y,z,w)+H(y,z,w,x)$$
for $x,y,z,w$ in $W$. Both terms vanish on pure blocks unless all $4$ blocks agree. Within one block $H-b(x,z)b(y,w)+b(x,w)b(y,z)$ is alternating. Indeed it is skew in each pair, symmetric under pair exchange and zero at $(x,y,x,y)$ by the norm identity. Polarizing first in $y$ and then in $x$ gives skew symmetry in the first and third slots. Hence cyclic summation of the $2$ terms cancels this alternating part, giving
$$S=2I-F-K,\qquad K(x\otimes y)=b(x,y)\sum_{a=1}^7 v_a\otimes v_a$$
on the square of one block with orthonormal basis $(v_a)$. The eigenvalues are $1,3,-6$ on symmetric traceless, alternating and scalar tensors. On mixed blocks $S=0$. Thus
$$E=I-(I-S)(I-S/3)(I+S/6)$$
is the projection onto $\bigoplus_i W_i\otimes W_i$. In particular the projector only uses the product, the pairing and the allowed permutations.

\smallskip
\noindent\emph{Step 3. Count injective graph maps.} Write $D=m(I-F)|_{W\otimes W}$ and $L=-D^tD$. For basis labels $x,y$ from different blocks $i,j$, the diagonal entry of $L$ is
$$L_{(x,y),(x,y)}=4\mathbf 1_{ij\in E(G)}\ell(x_i)\ell(y_j)$$
where the $2$ bits are read as integers. Thus the entry is $4$ for an edge with both bits set and zero otherwise. Indeed in the former case the commutator is twice a signed basis vector of square $-1$, by the formula for $P(x+y)$. In the latter case it vanishes. Exactly $4$ nonzero labels in each block have selected coordinate one.

For any simple test graph $H_0$ on $[d]$, $d\ge2$, introduce a copy of $W$ for each ordered pair $(i,j)$ of distinct vertices. For each fixed $i$ force all the corresponding legs $(i,j)$ to have the same block by multiplying copies of $E$ between the first such leg and all the others. For every $i<j$ impose $I-E$ on the legs $(i,j),(j,i)$. All these projections are diagonal in the chosen basis. Let $Q$ be their product. On those same pairs of legs put $L$ if $ij\in E(H_0)$ and the identity otherwise. Denote this tensor product over disjoint pairs by $R$. Then
$$\operatorname{Tr}(QR)= 64^{\#E(H_0)}49^{\binom d2-\#E(H_0)} \#\{\text{edge-preserving bijections }H_0\to G\}$$
where each edge of $H_0$ must go to an edge of $G$. In fact $Q$ selects an injection into the $d$ blocks. For a fixed injection the sums of diagonal entries on the independent pairs give $4\cdot4\cdot4=64$ for each required edge present, zero for a missing required edge and $7^2$ for each unconstrained pair.

The left side is a linear combination of products of connected contractions. To expand it, extend each $W$ leg by inserting $P_1$ on the full space. Replace each multiplication by the cubic tensor with its output index raised by the inverse pairing. A transpose just exchanges input and output legs using this pairing. Caps and cups cancel along a wire, permutations prescribe which legs to connect, and a vertex-free circle gives the known dimension $N$. All remaining components are cyclically ordered trivalent diagrams. Thus equality of connected contractions implies equality of the counts in the trace formula. Taking $H_0=G$ and then $H_0=G'$ gives edge-preserving bijections both ways. Equal edge counts force a graph isomorphism. For $d=1$ there is only one graph.
\end{proof}

The script \texttt{paper\_checks.py} verifies the one-block formulas for $T,S$ and the transfer formula on small diagrams.

\medskip
\noindent\textit{One genus at a time.} Theorem~\ref{ex:recover} uses the diagrams of all genera. What do we know about $G$ when only the diagrams of a fixed genus $g$ are available? Our answer is that we know precisely the polynomial $F_G^{(g)}$ from Section~\ref{ex:spin}. The main point is to produce crossings out of planar networks.

First observe that $T$ is planar. With the cyclic notation for the vertices the $2$ trees in $m_L(m_L\rho)^t$ give
$$(i,j,z),\quad (z,k,\mathrm{out}),\quad (k,j,w),\quad (w,i,\mathrm{in})$$
with $2$ triangular faces and both external legs on the remaining boundary. Inserting this disk in an edge leaves the genus unchanged.

Consider $2$ parallel strands in a diagram, and look at a single octonion block. The product in this block is $e_ae_b=(-1)^{f_0(a,b)}e_{a+b}$. Let $Q$ be the projection with $Qe_a={\bf1}_{a\ne0}e_a$, and put $Q_1=Q\otimes1$, $Q_2=1\otimes Q$. A rung between the strands exchanges a grade $c$, and the term $c=0$ is the identity. The other terms give the operator
$$Y(e_a\otimes e_b)=-\sum_{c\ne0}e_ae_c\otimes e_ce_b$$
where the sign comes from the pairing on the rung. Insert now $p$ copies of the operator $T$ from the proof of Theorem~\ref{ex:recover}, divided by $64$, on a strand or on the rung. This gives the operators $4^{-pQ_1}$, $4^{-pQ_2}$ and $1+4^{-p}Y$ respectively.

\begin{samepage}
\begin{lemma}\label{gen:crossing}
The algebra $\mathcal A$ generated by $I,Q_1,Q_2,Y$ is isomorphic to $\mathbb C\oplus\mathbb C\oplus M_2(\mathbb C)\oplus M_3(\mathbb C)$. On a single block
$$48F=(I-2Q_1)(I-2Q_2)(Y-I)(Y^2-2Y-27I)$$
where $F(e_a\otimes e_b)=e_b\otimes e_a$.
\end{lemma}
\end{samepage}

\begin{proof}
\emph{The operator $Y$.} It preserves the total grade $x=a+b$. For $x=0$ use the vectors $v_a=e_a\otimes e_a$. Since $e_a^2=-e_0$ for $a\ne0$ and distinct nonzero units anticommute, we get $Yv_0=-\sum_{b\ne0}v_b$, and $Yv_a=-v_0+\sum_{b\ne0,a}v_b$ for $a\ne0$. Thus $Y$ preserves the span of $v_0$ and $\omega=\sum_{b\ne0}v_b$, with $Yv_0=-\omega$ and $Y\omega=-7v_0+6\omega$, and it is $-1$ on the combinations of the $v_b$ with $b\ne0$ having zero sum of coefficients.

For $x\ne0$ use $v_a=e_xe_a\otimes e_a$ with $a\in U$. The associator sign is $(-1)^{\det}$, and $e_a,e_c$ anticommute precisely when $a,c$ are independent, so we obtain
$$Yv_a=-\sum_{b\ne a}(-1)^{\det(x,a,b)+\iota(a,b)}v_b,\qquad \iota(a,b)={\bf1}_{a,b\ {\rm independent}}$$
by comparing $(e_xe_a)e_c$ with $e_x(e_ce_a)$ for $b=a+c$. Put $l=v_0=e_x\otimes e_0$ and $r=-v_x=e_0\otimes e_x$. The $6$ other vectors form $3$ pairs $v_a,v_{a+x}$, and we denote by $p_1,p_2,p_3$ their sums and by $q_1,q_2,q_3$ their differences. The above signs are $+1$ inside a pair, and $-1$ between different pairs. With $\kappa=p_1+p_2+p_3$ this gives the formulas
$$Yl=r-\kappa,\qquad Yr=l-\kappa,\qquad Y\kappa=-6l-6r-3\kappa$$
as well as $Yq_i=-q_i$, and $Y=3$ on the combinations of $p_1,p_2,p_3$ with zero sum of coefficients.

\emph{The blocks.} Thus $\mathcal A$ acts on the span of $v_0,\omega$, in the same way on the $7$ copies of the span of $l,r,\kappa$, and by scalars on the remaining spaces $K_3$ and $K_{-1}$, of dimensions $7\cdot2=14$ and $6+7\cdot3=27$, where $Y$ is $3$ and $-1$. Here $Q_1,Q_2$ are the identity on $K_3,K_{-1}$. They are ${\rm diag}(0,1)$ on the first block, and ${\rm diag}(1,0,1)$, ${\rm diag}(0,1,1)$ on the second one. Consider the operators of this form, which make up an algebra $\mathcal B$ of dimension $4+9+1+1=15$. The flip fixes $v_0,\omega$, exchanges $l,r$, sends $v_a$ to $-v_{a+x}$ for $a\ne0,x$ and so $\kappa$ to $-\kappa$, and is $-1$ on $K_3$ and $1$ on $K_{-1}$. Hence it belongs to $\mathcal B$.

The eigenvalues of $Y$ on the first block are $7,-1$, with $v_0-\omega$ for $7$. On the second block $l-r$ has eigenvalue $-1$ and the plane spanned by $l+r,\kappa$ has eigenvalues $3,-5$, with $l+r+\kappa$ for $-5$. Thus the spectral projections at $7,-5$ isolate the first and second blocks respectively. On each, the joint projections of $Q_1,Q_2$ select the coordinate lines. Sandwiching the spectral projection between any $2$ coordinate projections gives a multiple of the corresponding matrix unit, with coefficient different from zero since all coordinates of the eigenvector are present and our bases are orthogonal. Subtracting these blocks from the projections at $3,-1$ isolates $K_3,K_{-1}$. This proves $\mathcal A=\mathcal B$.

For the flip we can do better. The polynomial
$$P(t)=\frac{(t-1)(t^2-2t-27)}{48},\qquad P(7)=P(-1)=1,\quad P(3)=P(-5)=-1$$
gives the correct signs on the first block and the scalar spaces. On the second block $P(Y)$ sends $l,r,\kappa$ to $-r,-l,-\kappa$. Multiplying on the left by $(I-2Q_1)(I-2Q_2)$ changes the signs on $l,r$ only. This proves the formula.
\end{proof}

The planar description of invariant tensors on the $7$ imaginary units goes back to Kuperberg~\cite{Ku}. Here the point is to use the same planar network in every block. A linear combination for a single crossing need not work after taking a $d$th tensor power. Instead we use the factorization
$$P(t)=\frac9{16}(1-t)\left(1-\frac{t}{1+2\sqrt7}\right)\left(1-\frac{t}{1-2\sqrt7}\right)$$
which requires only $3$ rungs. The program \texttt{crossing.py} checks the cubic identity on the $64$ basis vectors.

In fact the scalar multiples of products of the $3$ types of operators $4^{-pQ_i},I+4^{-p}Y$ are Zariski dense in $\mathcal A$. Let $H$ be the closure of the invertible ones in $\mathcal A^\times$. It is a group, since for $x\in H$ the descending chain $H\supset xH\supset x^2H\supset\ldots$ stabilizes, giving $xH=H$. Varying $4^{-p}$ over infinitely many values gives every invertible member of each pencil. Thus the Lie algebra contains $I,Q_1,Q_2$ and $(I+yY)^{-1}Y$ for small $y$, hence all powers of $Y$ and its spectral projections.

On each matrix block the off-diagonal matrix units have distinct nonzero pairs of weights for commutation with $Q_1,Q_2$. Interpolating these commuting operations on the projections at $7,-5$ therefore gives all off-diagonal units, separately in each block. Brackets give the diagonal differences and the original rank-one projections supply the missing traces. The projections at $3,-1$ then give the scalar blocks. This proves density since $\mathcal A^\times$ is connected.

\begin{center}
\begin{tikzpicture}[every node/.style={font=\small},scale=.95]
\begin{scope}
\draw[densely dotted] (.6,.8) circle (1.05);
\draw[very thick,citeblue] (0,0)--(1.2,1.6);
\draw[very thick,citeblue] (1.2,0)--(0,1.6);
\node at (.6,-.65) {crossing};
\end{scope}
\node at (2.55,.8) {$\longleftarrow$};
\begin{scope}[xshift=39mm]
\draw[densely dotted] (.6,.8) circle (1.05);
\draw[very thick,citeblue] (0,0)--(0,1.6) (1.2,0)--(1.2,1.6);
\foreach \y in {.3,.75,1.2}{\draw[very thick,citeblue] (0,\y)--(1.2,\y);}
\foreach \x/\y in {.6/.3,.6/.75,.6/1.2,0/1.47,1.2/1.47}{\draw[linkred,fill=white,thick] (\x,\y) circle (2.6pt);}
\node at (.6,-.65) {$3$ rungs};
\end{scope}
\begin{scope}[xshift=80mm]
\draw[thick,ink] (0,.8) .. controls (0,2.1) and (1.5,2.1) .. (2.4,1.65) .. controls (2.7,1.52) and (3.1,1.52) .. (3.4,1.65) .. controls (4.3,2.1) and (5.8,2.1) .. (5.8,.8) .. controls (5.8,-.5) and (4.3,-.5) .. (3.4,-.05) .. controls (3.1,.08) and (2.7,.08) .. (2.4,-.05) .. controls (1.5,-.5) and (0,-.5) .. (0,.8);
\foreach \x in {1.45,4.35}{
\draw[thick,ink] (\x-.45,.86) .. controls (\x-.2,.62) and (\x+.2,.62) .. (\x+.45,.86);
\draw[thick,ink] (\x-.33,.77) .. controls (\x-.12,.95) and (\x+.12,.95) .. (\x+.33,.77);}
\draw[very thick,citeblue] (1.45,.8) ellipse (.95 and .62);
\draw[very thick,urlgreen] (4.35,.8) ellipse (.95 and .62);
\draw[very thick,linkred] (1.75,.9) .. controls (2.3,1.25) and (3.5,1.25) .. (4.05,.9);
\draw[very thick,linkred,densely dashed] (1.75,.9) .. controls (2.3,.62) and (3.5,.62) .. (4.05,.9);
\node at (2.9,-.65) {closed curves in genus $2$};
\end{scope}
\end{tikzpicture}
\par\smallskip
{\footnotesize The $5$ marks indicate positions for powers of $T$. On the right a curve meets both handles.}
\end{center}

\begin{samepage}
\begin{theorem}\label{gen:density}
For graphs on $[d]$ and $g\ge1$ we have
$$g\in\mathcal G(L_G,L_{G'})\quad\Longleftrightarrow\quad F_G^{(g)}=F_{G'}^{(g)}\quad\Longleftrightarrow\quad E_G^{(g)}=E_{G'}^{(g)}$$
where $E_G^{(g)}$ is the complete weight enumerator. Put $c=\binom{g4^g}{2}$ and $a=5c+4^g-1$. A family of at most $(d+1)^a$ connected diagrams of genus $g$, each with at most $6c+4da$ vertices, suffices to test agreement.
\end{theorem}
\end{samepage}

\begin{proof}
Proposition~\ref{gen:types} gives the second equivalence. By Theorem~\ref{ex:transfer} and the even and odd sector formula, equality of the spin polynomials gives agreement. Write $f=F_G^{(g)}-F_{G'}^{(g)}$. We construct enough diagrams to recover this homogeneous polynomial of degree $d$.

\emph{Step 1. Draw closed curves.} Identify $S$ with the first binary homology of the surface, using intersection as pairing. The scalar flow is a cycle, dual to the cocycle of Section~\ref{ex:spin}. Use one immersed circle for each $\gamma\ne0$ in $S$, with transverse double crossings and disk faces.

To see this explicitly, identify opposite sides of a regular $4g$-gon with boundary directions reversed. The $2g$ diameters joining opposite midpoints give a bouquet with one disk face, since all polygon corners are identified. Their classes form a basis, as the intersection matrix has zeros on the diagonal and ones elsewhere and is invertible in even size. Move the matched endpoints slightly so that all pairwise crossings persist and there are no triple points. This splits the central crossing into a connected planar graph inside a disk, adding only disk faces.

For each remaining class take the corresponding subset of the basis. Visit the selected side pairs in cyclic order, crossing the identification once at each pair and joining successive visits by straight chords in the polygon. This gives one circle of the required class, since its side crossings give its coordinates. Choose distinct generic endpoints. Each new curve meets the original system by nondegeneracy of intersection, so the faces remain disks. There are $g4^g$ chords in all, since each basis element occurs $2^{2g-1}$ times. Thus the number of crossings is at most $c$.

\emph{Step 2. Interpolate the crossings.} Replace each crossing inside a small disk by a ladder of $3$ rungs. Use a parameter on each rung, one on each outgoing strand and one on each original circle away from the crossings. In a single block the factors are
$$I+yY,\qquad I+(z-1)Q_i,\qquad I+(u-1)Q$$
respectively. For any parameter $4^{-p}$ with $0\le p\le d$ use $p$ copies of the planar disk $T/64$ in that position. The result is a genuine connected trivalent diagram up to a known scalar. Indeed the ladder connects all $4$ ends, keeps the outside regions separate and adds only disks. Each insertion adds $4$ vertices, besides the $6$ per crossing.

The one-block activity at each class is separately affine in these parameters. Indeed the grades outside a disk determine the homology class, since fillings of the same boundary differ by cycles inside the disk. Thus replacing a disk by a linear combination changes every activity linearly. On the grid, $f$ of the activity vector is zero by the assumed tests, since the common normalizations only multiply this value by a scalar. Its degree in each parameter is at most $d$. Interpolation lets us specialize the $3$ rung parameters to $-1,-1/(1+2\sqrt7),-1/(1-2\sqrt7)$ and the $2$ outgoing parameters to $-1$. By Lemma~\ref{gen:crossing} this gives the ordinary flip in one block up to a scalar, which we remove by homogeneity.

\emph{Step 3. Recover the coefficients.} The circles now carry independent grades $a_\gamma\in U$. A circle contributes $\ell(a_\gamma)\gamma$ to the class. Three grades different from zero have $\ell=0$ and $4$ have $\ell=1$. Hence the activity vector is the convolution on $S$ of the factors
$$(1+3u_\gamma)\delta_0+4u_\gamma\delta_\gamma,\qquad \gamma\ne0$$
with no crossing signs in this one-block calculation. At $u=0$ we have $w_0=1$, and the linear terms give
$$w_\gamma/w_0=4u_\gamma+O(\|u\|^2)\qquad(\gamma\ne0)$$
near the origin. If $f(1,z)$ had a first nonvanishing homogeneous part, that part evaluated at $4u$ would survive in $f(w)/w_0^d$. Thus $f(1,z)=0$ and homogeneity gives $f=0$.
\end{proof}

There is a distinction between the crossing of a single block and the crossing of the whole algebra. Put $b(x,y)=\sum_{i<j,\,ij\in E(G)}\ell(x_i)\ell(y_j)$ and $De_{x,y}=(-1)^{b(x,y)}e_{x,y}$, where $e_{x,y}=e_x\otimes e_y$. A rung of grade $z$ adds the sign exponent
$$b(x,z)+b(z,y)+b(z,z)=b(x+z,z+y)+b(x,y)$$
so each ladder on $A_G$ is conjugated by $D$ from a tensor product of identical ladders. The resulting crossing on $A_G$ is $DFD$, sending $e_{x,y}$ to $(-1)^{b(x,y)+b(y,x)}e_{y,x}$. In particular the edges of $G$ still contribute their interaction signs.

The programs \texttt{ribbon.py} and \texttt{genus\_density.py} give sample activities in genera $1,2$. On the polynomial side, setting unused subsets equal to $\emptyset$ shows that agreement descends to every lower genus. Indeed the number of elements of each subset is determined by the monomial of the enumerator. Genus $0$ always gives agreement for the same $d$.

\begin{samepage}
\begin{proposition}\label{gen:upper}
Let $G,G'$ be simple graphs on $[d]$, and suppose that $G$ has an independent set or a clique with $k<d$ elements. If their contractions agree in some genus $g\ge d-k$, then $G\simeq G'$. In particular for $d\ge3$ an agreement in genus $d-2$ is enough.
\end{proposition}
\end{samepage}

\begin{proof}
Let $B$ be this set, let $i_1,\ldots,i_{d-k}$ be the other vertices, and take $A_j=\{i_j\}$ for $j\le d-k$, and $A_j=\emptyset$ for $j>d-k$. By Theorem~\ref{gen:density} and Proposition~\ref{gen:types} there are subsets $A'_j$ of the vertices of $G'$ with the same number of vertices of each type. The numbers of elements and of common elements of the sets $A_j$ are determined by the types, so $A'_j=\{i'_j\}$ with distinct vertices $i'_j$. Choose a bijection between the vertices preserving the types. It sends $i_j$ to $i'_j$, and it preserves all the edges having at least one end outside $B$. Both graphs have the same number of edges, as seen using subsets with $1$ element. Thus $G'$ has as many edges as $G$ inside the image of $B$, namely none or all of them, and the bijection is an isomorphism. For the last assertion note that any $2$ vertices form an independent set or a clique.
\end{proof}

There is another description of what a handle detects. Regard the adjacency matrix $M$ as an element of the space $\mathcal M_d$ of alternating binary matrices. For the rank decomposition of this space see Delsarte and Goethals~\cite{DG}. Use the pairing
$$[B,M]=\sum_{i<j}B_{ij}M_{ij},\qquad \widehat\mu(B)=\sum_{M\in\mathcal M_d}(-1)^{[B,M]}\mu(M)$$
on the upper triangles. Let $\mu_G$ count all $d!$ relabelings of $G$, with multiplicities.

\begin{samepage}
\begin{theorem}\label{fourier}
Agreement in genus $g$ is equivalent to
$$\widehat\mu_G(B)=\widehat\mu_{G'}(B)\qquad(\operatorname{rank}B\le2g)$$
on $\mathcal M_d$. If $G,G'$ are nonisomorphic and agree in genus $h$, then
$$d\ge 2h+2,\qquad d!\ge\prod_{i=1}^{h}(1+4^i)$$
so in particular $d\log_2d>h(h+1)$.
\end{theorem}
\end{samepage}

\begin{proof}
For spins $s_1,\ldots,s_d$ put $B_{ij}=\langle s_i,s_j\rangle$ and let $n_t$ count occurrences of $t$. The coefficient of $\prod_t w_t^{n_t}$ in $F_G^{(g)}$, multiplied by $\prod_t n_t!$, equals $\widehat\mu_G(B)$. Indeed a permutation gives a spin assignment and each assignment occurs with this multiplicity. The matrices $B$ obtained are precisely those of rank at most $2g$, by splitting off symplectic planes. This proves the equivalence by Theorem~\ref{gen:density}, with genus $0$ immediate.

For distinct graph classes let $2k$ be the least rank distinguishing the transforms, which exists by Fourier inversion. Thus $d\ge2k\ge2h+2$. Write a distinguishing matrix as $TBT^t$ with $T$ of size $d\times 2k$ and $B$ invertible. Push $\mu_G-\mu_{G'}$ forward by $M\to T^tMT$, obtaining a function $f$ on $\mathcal M_{2k}$. Expanding both upper triangles gives
$$[C,T^tMT]=[TCT^t,M]$$
for alternating $C$. Thus $\widehat f(B)\ne0$, whereas $\widehat f(C)=0$ for every singular $C$.

For each invertible $C\in\mathcal M_{2k}$ we claim
$$\sum_{A\in\mathcal M_{2k}}(-1)^{[C,A]}X^{\operatorname{rank}(A)/2}=\prod_{j=0}^{k-1}(1-4^jX)$$
as polynomials of degree at most $k$. At $X=4^{-j}$ the weight is the probability that $A$ kills $j$ uniform random vectors sampled with replacement. Fix the sampled vectors and let $U$ be their span. For $0\le j<k$ the ordinary orthogonal complement $U^\perp$ has dimension greater than $k$. It cannot be totally isotropic for $C$. Choose $u,v$ in it with $u^tCv=1$. Translation by $uv^t+vu^t$ preserves the condition $AU=0$ and reverses the sign. This gives the $k$ roots, and the constant term is $1$.

Choose $M_0$ maximizing $|f|$. By Fourier inversion and the identity at $X=-1$,
$$\sum_A(-1)^{\operatorname{rank}(A)/2}f(M_0+A)=f(M_0)\prod_{j=0}^{k-1}(1+4^j)$$
since only invertible frequencies occur. The support has at most $2d!$ elements. Taking absolute values and canceling $2|f(M_0)|$ proves the factorial bound. The last inequality follows by comparison with $4^{1+\ldots+h}$ for $h>0$ and from $d\ge2$ for $h=0$.
\end{proof}

\section{The exact cutoff}

Fix $h\ge1$ and take $m=4^h+1$ terminals in Proposition~\ref{ex:gadget}. The number of vertices is
$$d=2m+m!\left(1+m+\frac{m(m+1)}2\right)$$
by counting terminals, permutation vertices, middle vertices and leaves in the $2$ copies. In genus $g\le h$ there are only $4^g<m$ spins. Thus all the contractions coincide. Theorem~\ref{ex:recover} assures eventual separation. The question is whether the first available genus suffices, with the interaction prescribed by the surface.

\begin{samepage}
\begin{theorem}\label{gen:exact}
Let $h\ge1$ and $m=4^h+1$. Then the loops $L,L'$ of the graphs $G_1,G_{(12)}$ satisfy
$$\mathcal G(L,L')=\{0,1,\ldots,h\}$$
so the first separation occurs in genus $h+1$. Consequently, each set $\{0,\ldots,h\}$ with $h\ge0$ is the exact set of agreeing genera of $2$ nonassociative code loops of the same order, with the same associator and with center and nucleus of order $2$.
\end{theorem}
\end{samepage}

\begin{proof}
We know that the loops agree through genus $h$. By Theorem~\ref{gen:density} and the remark on descent following it, we must show that the polynomials $F^{(h+1)}$ of the $2$ graphs differ. Write $S=\mathbb F_2^{2h+2}$ and $J_{s,t}=(-1)^{\langle s,t\rangle}$.

\emph{Step 1. A determinant formula.} For $\sigma=(\sigma_1,\ldots,\sigma_m)\in S^m$ let $\phi(\sigma)$ be the sum of the weights inside one copy of $R_m$ with terminal spins $\sigma$, including the terminal activities. This function is invariant under $A_m$, so $\delta(\sigma)=\phi(\sigma)-\phi(\sigma\circ(12))$ is antisymmetric. For a subset $A\subset S$ with $m$ elements, listed in a fixed order, write $\delta(A)$ for the corresponding value. By gluing the $2$ copies along the matchings we obtain

$$
\begin{aligned}
\mathcal Z(G_1;w,J)-\mathcal Z(G_{(12)};w,J)
&=\frac12\sum_{\sigma,\sigma'}\delta(\sigma)\delta(\sigma')\prod_i J_{\sigma_i,\sigma'_i}\\
&=\frac{m!}2\sum_{A,B}\delta(A)\delta(B)\det J_{A,B}
\end{aligned}
$$
where $J_{A,B}$ has rows $A$ and columns $B$. Indeed simultaneous transposition of the terminal lists preserves the product, and summing the alternating terms over the relative permutation gives the determinant.

\emph{Step 2. Expansion near a single spin.} Take $w=\delta_0+\varepsilon v$ with $v_0=0$, and put $\bar v_z=\sum_tv_t(J_{z,t}-1)$. The leaves at a middle vertex with spin $z$ contribute powers of $\lambda_z=\sum_tw_tJ_{z,t}$, and $\lambda_z-\lambda_0=\varepsilon\bar v_z$. The path number $i$ from a vertex $p_\pi$ with spin $\tau$ to a terminal with spin $x$ gives $g_i(\tau+x)$, where
$$g_i(x)=\sum_zw_z\lambda_z^iJ_{z,x}=\lambda_0^i\Big(1+\varepsilon\sum_zv_z\Big(1+\frac{\varepsilon\bar v_z}{\lambda_0}\Big)^iJ_{z,x}\Big)$$
because $J_{\tau,z}J_{z,x}=J_{z,\tau+x}$. Thus $\phi(\sigma)=\prod_iw_{\sigma_i}\prod_{\pi\in A_m}\Phi_\pi$, with $\Phi_\pi=\sum_\tau w_\tau\prod_ig_i(\tau+\sigma_{\pi(i)})$, and after removing the factor $\prod_i w_{\sigma_i}$ from $\delta(\sigma)$ we have the product over the even permutations minus the one over the odd permutations.

All $\Phi_\pi$ have constant term $1$. Take formal logarithms and set $R_i^\tau(x)=g_i(\tau+x)/g_i(x)$. The contribution $\sum_i\log g_i(\sigma_{\pi(i)})$ cancels in the alternating sum. Expanding the other logarithm gives
$$
\sum_\pi\operatorname{sgn}(\pi)\log\Phi_\pi
=\sum_{r\ge1}\frac{(-1)^{r+1}\varepsilon^r}{r}
\sum_{\tau_1,\ldots,\tau_r}\Big(\prod_a v_{\tau_a}\Big)
\det\left[\prod_a R_i^{\tau_a}(\sigma_j)\right]_{i,j=1}^m
$$
by the determinant expansion. After cancellation of $\lambda_0^i$, each entry has constant term $1$ and its coefficient of $\varepsilon^k$ for $k\ge1$ has degree at most $k-1$ in $i$. Indeed the binomial expansion gives this bound for a single factor, and a product of $b$ positive-order terms has degree at most $k-b$.

For $0\le e<m$ replace row $e+1$ by the $e$th forward difference of the original rows at $i=1$. This triangular operation preserves the determinant. Each row with $e\ge1$ now starts in order at least $e+1$. Put $N=m(m+1)/2$. The total cost in these rows is $N-1$, so only $r=1$ contributes in order $N$. Here the difference of $i^e$ is $e!$, canceling the denominator in the highest coefficient of $\binom ie$. Subtracting the denominator contribution from the numerator gives
$$D_0^\tau(x)=1,\qquad D_e^\tau(x)=\sum_zv_z\bar v_z^e(J_{z,\tau}-1)J_{z,x}\quad(e\ge1)$$
as the first possible entries. Exponentiating preserves this leading difference since both products have constant term $1$. Thus
$$
\delta(\sigma)=\varepsilon^N\prod_iw_{\sigma_i}\big(\Psi(\sigma)+O(\varepsilon)\big),\qquad
\Psi(\sigma)=\sum_\tau v_\tau\det\big[D_e^\tau(\sigma_j)\big]_{0\le e<m,\,1\le j\le m}
$$
where subsets containing $0$ have the lowest possible order. The coefficient of $\varepsilon^{2N+2m-2}$ in the difference of Step 1 is therefore
$$\frac{m!}2\sum_{A,B\ni0}v_Av_B\Psi(A)\Psi(B)\det J_{A,B},\qquad v_A=\prod_{s\in A,\,s\ne0}v_s$$
and it remains to find $v$ such that this number is nonzero.

\emph{Step 3. The choice of the spins.} Let $\tau_0\in S$ be nonzero. Suppose that $Z\subset S-\{0\}$ has $m-1=4^h$ elements and the following properties.

\smallskip
\noindent$(1)$ We have $\langle z,\tau_0\rangle=1$ for all $z\in Z$.

\noindent$(2)$ The matrix $J_{A,A}$ with $A=\{0\}\cup Z$ is invertible.

\noindent$(3)$ No $t\in Z$ satisfies $\langle t,z\rangle=1$ for all $z\in Z-\{t\}$.

\smallskip
\noindent Let $v$ be supported on $Z\cup\{\tau_0\}$, with $v_{\tau_0}=\eta$. Only the $z$ with $\langle z,\tau\rangle=1$ contribute to $D_e^\tau$, and when there are fewer than $m-1$ of them the $m-1$ rows with $e\ge1$ are dependent. For $\tau\in Z$ this is always the case, even with $z=\tau_0$ included, by property $(3)$. Hence only $\tau=\tau_0$ remains, and
$$\Psi(A)=\eta\,(-2)^{m-1}\prod_{z\in Z}v_z\bar v_z\prod_{z<z'}(\bar v_{z'}-\bar v_z)\,\det J_{A,A}$$
by taking $0$ first in $A$ and factoring the matrix with first row $J_{0,x}=1$. The order of $Z$ is the same in $A$ and in the Vandermonde product. At $\eta=0$ the numbers $\bar v_z$ with $z\in Z$ are linear forms in the other variables. They are nonzero and distinct because the rows of $J_{A,A}$ are distinct and the row of $0$ consists of ones. So the coefficient of $\eta$ in $\Psi(A)$ is nonzero for generic $v$. Every other contributing subset containing $0$ must also contain $\tau_0$. For such a $B$, both $v_B$ and $\Psi(B)$ have a factor $\eta$. The coefficient of $\eta^2$ in our number is then $\frac{m!}2$ times the square of a nonzero number times $\det J_{A,A}$, which is nonzero.

\emph{Step 4. Existence.} Write $S=U\oplus K$ as an orthogonal sum, with $U=\mathbb F_2^{2h}$ and $K$ spanned by $k,\tau_0$ with $\langle k,\tau_0\rangle=1$. For $h=1$ let $a,b$ be a symplectic basis of $U$ and take $Z=\{k,k+a,k+b,k+\tau_0+a\}$. Property $(1)$ is clear. For $(3)$ note that $k$ is orthogonal to $k+a$ and to $k+b$, and that $k+b$ is orthogonal to $k+\tau_0+a$. For $(2)$ we have $\det J_{A,A}=16$. For $h\ge2$ choose $u_0\in U$ nonzero and take
$$Z=\{k+u:u\in U,\,u\ne0\}\cup\{k+\tau_0+u_0\}$$
which satisfies $(1)$. For $(3)$ observe that $u\ne0$ is orthogonal to some $u'\ne0,u$, as its orthogonal has $2^{2h-1}\ge8$ elements, and that $k+\tau_0+u_0$ is orthogonal to $k+u$ when $\langle u_0,u\rangle=1$. For $(2)$, let $n=4^h$ and let $H$ be the matrix of signs of $U$, so that $H^2=nI$. The rows $0$ and $k+u$ of $J_{A,A}$ restrict to $H$. The last row restricts to $r=-He_{u_0}+2e_0$. With $H^{-1}r=-e_{u_0}+\frac2n\sum_ue_u$ the Schur complement is
$$1-r\cdot H^{-1}r=1-\Big(1+\frac4n\Big)=-\frac4n$$
so $\det J_{A,A}=-\frac4n\det H$ is nonzero. This proves the first assertion.

At $h=0$ the choice $m=5$ would still give agreement on the torus. Instead take the $2$ graphs on $2$ vertices. Their numbers of edges are different, so the polynomials $F^{(1)}$ are different, and the loops agree only on the sphere.
\end{proof}

The disjoint union of graphs corresponds to the central product of loops, with the central signs identified. Our polynomials allow cancellation for this operation, and this gives a stability property of the set of agreeing genera.

\begin{samepage}
\begin{proposition}\label{gen:stable}
For simple graphs $G,G'$ on $[d]$, any simple graph $K$ and any $n\ge1$ we have
$$\mathcal G(L_{G\sqcup K},L_{G'\sqcup K})=\mathcal G(L_G,L_{G'})=\mathcal G(L_{nG},L_{nG'})$$
where $nG$ denotes the disjoint union of $n$ copies of $G$.
\end{proposition}
\end{samepage}

\begin{proof}
Genus $0$ belongs to all these sets. For $g\ge1$ we use Theorem~\ref{gen:density}. The spin sums factor over disjoint unions, so $F_{G\sqcup K}^{(g)}=F_G^{(g)}F_K^{(g)}$ and $F_{nG}^{(g)}=(F_G^{(g)})^n$. These polynomials are nonzero, as they take the value $1$ at $w=\delta_0$. Since a polynomial ring has no zero divisors, we can cancel $F_K^{(g)}$, and this gives the first equality. If the powers of order $n$ of $F_G^{(g)}$ and $F_{G'}^{(g)}$ are equal, then these polynomials are proportional, by unique factorization. The value at $\delta_0$ shows that they are equal.
\end{proof}

This cancellation gives whole families in which every pair first separates at the same genus.

\begin{samepage}
\begin{corollary}\label{gen:families}
For $h\ge0$ and $r\ge2$ there are $r$ code loops of the same order with a common nondegenerate associator and pairwise nonisomorphic complex algebras such that
$$\mathcal G(L_i,L_j)=\{0,\ldots,h\}\qquad(i\ne j)$$
with center and nucleus of order $2$ in every case.
\end{corollary}
\end{samepage}

\begin{proof}
Use the pair $G,G'$ of Theorem~\ref{gen:exact}. For $0\le j<r$ take the disjoint union of $j$ copies of $G$ and $r-1-j$ copies of $G'$. For $i<j$, cancel the common copies. This leaves $j-i$ copies of each graph on the respective sides, giving exactly the original set of genera by Proposition~\ref{gen:stable}. Theorem~\ref{ex:recover} and Lemma~\ref{ex:loop} give the other assertions.
\end{proof}

Let $P_q$ be the homomorphism polynomial of Markstr\"om~\cite{Markstrom}, with $q$ independent activities and a symmetric interaction whose upper triangular entries, including the diagonal, are independent variables. Wang~\cite{Wa} proved strict separation at each successive number of states, even for prescribed positive activities. Here we can compute the precise threshold for our graphs too.

\begin{samepage}
\begin{proposition}\label{gen:hompoly}
For $m\ge5$ we have $P_q(G_1)=P_q(G_{(12)})$ precisely when $q<m$.
\end{proposition}
\end{samepage}

\begin{proof}
For $q<m$ this is Proposition~\ref{ex:gadget}. Since $P_q$ determines the polynomials of lower order, it remains to find activities and an interaction on $m$ spins $0,1,\ldots,m-1$ giving different sums. Take $J_{0,x}=1$ for all $x$, and keep the other entries free. Steps 1 and 2 of the proof of Theorem~\ref{gen:exact} apply, with $g_i(\tau+x)$ replaced by $\sum_zw_z\lambda_z^iJ_{\tau,z}J_{z,x}$. The only subset $A$ with $m$ elements is now the whole set of spins, and the same computation gives
$$\Psi(A)=\Big(\sum_{\tau\ge1}v_\tau\prod_{z\ge1}(J_{\tau,z}-1)\Big)\prod_{z\ge1}v_z\bar v_z\prod_{1\le z<z'}(\bar v_{z'}-\bar v_z)\,\det J$$
where $\bar v_z=\sum_tv_t(J_{z,t}-1)$. Choose $J_{st}=2+\delta_{st}$ and $v_s=s$ for positive indices. Then $\det J=m$ by the Schur complement, $\bar v_z=\sum_{t>0}v_t+v_z$ for $z>0$, and the first factor is $2\sum_{t>0}v_t$. Thus the leading coefficient $\frac{m!}2v_A^2\Psi(A)^2\det J$ is different from zero.
\end{proof}

The programs \texttt{exact\_cutoff.py} and \texttt{explicit\_subset.py} test the expansion and the choice of spins. General interactions are treated by \texttt{homomorphism\_polynomials.py}. For a related hierarchy using homomorphisms from graphs of bounded genus into a fixed graph, see Neuen and Seppelt~\cite{NS}.

\section{The toroidal polynomial}\label{ex:torus}

Fix the number $d$ of blocks. On the torus the interaction is negative exactly for distinct nonzero spins. In the order $00,10,01,11$ this gives
$$F_G(w)=\mathcal Z(G;w,J),\qquad J=\begin{pmatrix}1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1\end{pmatrix}$$
where the variables of $F_G$ are the $4$ activities. This is $F_G^{(1)}$. We can improve the general test of Theorem~\ref{gen:density} considerably here.

\begin{samepage}
\begin{theorem}
Let $\Theta_{pqr}$ be the toroidal theta graph with $p,q,r$ copies of the operator $T$ from the proof of Theorem~\ref{ex:recover} inserted on its $3$ edges respectively. Then
$$F_G=F_{G'}\quad\Longleftrightarrow\quad Z_G(\Theta_{pqr})=Z_{G'}(\Theta_{pqr})\quad(0\le p,q,r\le d)$$
where equality on the right is required for every indicated choice. Both conditions are equivalent to equal contractions on every diagram of genus $1$. These $(d+1)^3$ tests have at most $2+12d$ vertices each.
\end{theorem}
\end{samepage}

\begin{proof}
Sufficiency of polynomial equality follows from Theorem~\ref{ex:transfer}. Conversely take $2$ vertices with identical cyclic lists of edges, the one-face toroidal theta graph. A flow has grades $a,b,a+b$. Its sign is $(-1)^{C(a,b)}$, since the $2$ vertex phases cancel. On each edge insert copies of the operator $T=m_L(m_L\rho)^t$ from the proof of Theorem~\ref{ex:recover}. The planar disk multiplies a term at grade $a$ by $64^d4^{-\#\{i:a_i\ne0\}}$ and preserves the genus.

Use $p,q,r$ insertions on the respective edges. Divide the odd value by $64^{d(p+q+r)}$ and put $x=4^{-p}$, $y=4^{-q}$, $z=4^{-r}$. The result is $F_G$ at
$$
\begin{aligned}
 w_{00}&=1+3(xy+xz+yz)-6xyz, & w_{10}&=4xz-12xyz,\\
w_{01}&=4yz-12xyz, & w_{11}&=4xy-12xyz
\end{aligned}
$$
with the spins indexed by the selected bits of the $2$ grades at each position. The cross terms of $C$ give $J$. Within a block the sign is negative precisely for linearly independent grades. For spin zero both grades are in a plane. There is one zero pair, $3$ choices for each of the $3$ types with one zero among $a_i,b_i,a_i+b_i$, and $6$ independent pairs. For each other spin there are $4$ dependent and $12$ independent pairs.

The substituted polynomial has degree at most $d$ in each variable. Taking $0\le p,q,r\le d$ determines it by interpolation. To recover a homogeneous polynomial of degree $d$ from this substitution, divide by $w_{00}^d$ near the origin. The leading terms of the ratios are
$$\frac{1}{w_{00}}(w_{10},w_{01},w_{11})=(4xz,4yz,4xy)+O\big((|x|+|y|+|z|)^3\big)$$
as $(x,y,z)$ tends to zero. Distinct monomials in these $3$ leading terms have distinct exponent vectors because the $3$ exponent vectors are linearly independent over $\mathbb Q$. Thus the lowest nonzero homogeneous part of a difference polynomial in the ratios cannot vanish upon substitution. This proves injectivity. The even and odd sector formula passes between odd and full values.
\end{proof}

\begin{samepage}
\begin{proposition}\label{ex:seven}
For each fixed $1\le d\le7$ and all simple graphs on $[d]$ we have
$$Z_G(\Theta_{002})=Z_{G'}(\Theta_{002})\quad\Longleftrightarrow\quad G\simeq G'$$
so one toroidal diagram with $10$ vertices suffices.
\end{proposition}
\end{samepage}

\begin{proof}
Use $(p,q,r)=(0,0,2)$. Multiplying the $4$ activities by $16$ gives $(64,-8,-8,52)$. Thus the odd value is $256^d F_G(64,-8,-8,52)$. The following finite certificate records the number of graph classes and the numbers of distinct evaluations for zero, one and $2$ insertions on the last edge.
$$
\begin{array}{|c|rrrrrrr|}\hline
d&1&2&3&4&5&6&7\\ \hline
\text{Graphs}&1&2&4&11&34&156&1044\\
r=0&1&2&4&11&33&135&720\\
r=1&1&1&3&9&27&127&849\\
r=2&1&2&4&11&34&156&1044\\ \hline
\end{array}
$$
For reproducibility, encode a graph by a bit mask on the $\binom d2$ unordered pairs in lexicographic order. The following algorithm uses only integers.
\begin{verbatim}
for each graph mask g in increasing order:
    if marked(g): continue
    mark every image of g under the d! permutations
    total = 0
    for each word s of length d on four symbols:
        mask = pairs with distinct nonzero endpoint symbols
        sign = (-1)^popcount(g AND mask)
        total += sign * product of the activities in s
    record total
\end{verbatim}
Each orbit occurs once, since it first appears at its least mask. For the row labeled by $r$ use activities $(4^{r+1},-8,-8,4^{r+1}-12)$, obtained by scaling by $4^r$. The implementation \texttt{torus\_blocks.py} groups words of equal multiplicities before evaluation. It independently recovers the $10$-vertex weights $(16384,-2048,-2048,13312)$ from all $8^6$ one-block flows, and checks the $5$ face lengths $3,3,3,3,18$. The last row attains the full orbit count in every column.
\end{proof}

Thus toroidal agreement of 2 nonisomorphic graphs in this family requires at least $8$ blocks.

\section{The first separation in genus 2}

For $h=1$ the parity construction uses $2530$ vertices. We can do much better. Here are $2$ graphs on vertices $0,\ldots,7$, with an edge $ij$ written as a $2$-digit word. They share the $13$ edges
$$01,\ 02,\ 04,\ 05,\ 06,\ 12,\ 13,\ 15,\ 16,\ 23,\ 25,\ 34,\ 37$$
and we adjoin $24,07,47$ for $G$ and $26,17,57$ for $G'$. The vertex of degree $2$ has neighbors of degrees $5$ and $6$ in $G$, and $4$ and $5$ in $G'$.

\begin{samepage}
\begin{proposition}\label{ex:smallprop}
The $2$ code loops have order $2^{25}$. They agree on all spherical and toroidal diagrams. They are separated by the connected $6$-vertex diagram with cyclic edge triples
$$(7,4,8),\ (7,3,5),\ (2,6,4),\ (0,6,8),\ (3,1,0),\ (5,2,1)$$
where occurrences of the same label are paired.
\end{proposition}
\end{samepage}

\begin{proof}
This is a finite integer calculation, with reproducible code in \texttt{genus.py}. The sphere assertion follows from Theorem~\ref{ex:transfer} with one spin. For the torus, label the $4$ spins $0,1,2,3$ with $0$ the zero vector. The symplectic sign is negative exactly for distinct nonzero spins. Apply the following calculation to both graphs.
\begin{verbatim}
start with a zero counter indexed by the four multiplicities
for s in {0,1,2,3}^8:
    n = the four multiplicities of the symbols of s in order
    k = number of edges ij with s[i],s[j] nonzero and distinct
    counter[n] += (-1)^k
\end{verbatim}
All $\binom{11}{3}=165$ coefficients agree. Thus the $2$ spin polynomials at this interaction agree for arbitrary activities.

For the displayed diagram, number the slots $0,\ldots,17$ in order. The face walk, crossing an edge and moving to the next slot, is
$$0,4,13,15,3,1,6,17,14,10,8,2,9,12,5,16,7,11$$
so there is one face and $2-2g=6-9+1=-2$. The cycle rank is $4$. Use the grades on edges $5,6,7,8$ as independent inputs. The $9$ edge grades in order are the binary subset sums with masks
$$(10,15,14,5,12,1,2,4,8)$$
where bit zero selects the first input. The masks sum to zero over the binary field at each vertex, so this parametrizes every flow.

For each of the $8^4$ lists of $4$ one-block grades, sum the sign $(-1)^{\Phi_{f_0}}$ according to the $4$ selected bits, viewed as a spin $s$ with $0\le s\le15$. The resulting list of activities is
$$
\begin{aligned}
 &(16,-32,-128,-32,-128,-128,-32,-32,\\
 &\hspace{10mm}-128,-32,-32,-128,-32,-32,-32,-32)
\end{aligned}
$$
in order of increasing $s$. For spins $s,t$, let $x_a,y_a$ be their respective scalar flows on edge $a$ from the same masks. In these coordinates the interaction is
$$J_{s,t}=(-1)^{\sum_{(a,b,c)}(x_a y_b+x_c y_c)+\sum_{a=0}^8 x_a y_a}$$
by the edge-coupling term of the graph factor formula. To evaluate the spin sums begin with the vertex activity factors and the edge interaction factors. For each vertex multiply all factors containing that vertex, sum the result over its $16$ spins and replace those factors by this single partial sum. This is distributivity over a finite sum. For $G$ use the order $6,5,1,2,0,3,4,7$, and for $G'$ use $4,6,7,0,1,2,3,5$. The $2$ odd evaluations are respectively
$$453228920493284786176,\qquad10477402298584662016$$
and the even and odd sector formula gives distinct full contractions.
\end{proof}

Together with Proposition~\ref{ex:seven}, this proves that $8$ is the least number of blocks for torus agreement between nonisomorphic graphs in this family.

The second evaluation of these sums uses \texttt{cuda\_genus.py}. The comparison is organized by \texttt{check.py}.

\medskip
The activities of the diagram in Proposition~\ref{ex:smallprop} have a simple description. They come from a quadratic form $q$ on $\mathbb F_2^4$ satisfying $q(s+t)+q(s)+q(t)=\langle s,t\rangle$ and having $6$ zeros. We have $w_0=16$, then $w_s=-128$ at the $5$ nonzero zeros of $q$, and $w_s=-32$ at the $10$ spins with $q(s)=1$. Also, by Proposition~\ref{gen:types} each of the $2$ values there is a sum over the $2^{16}$ pairs of subsets of the $8$ vertices. This gives an independent verification of both values.

\medskip
\noindent\textit{Graphs with few blocks.} By Theorem~\ref{gen:density} the question of agreement in genus $1$ or $2$ for given graphs becomes finite. We have to compare the numbers of subsets, or of pairs of subsets, with given numbers of vertices of each type. This can be done for all the graphs on at most $10$ vertices.

\begin{samepage}
\begin{theorem}\label{gen:small}
Let $G,G'$ be nonisomorphic simple graphs on $[d]$ with $d\le10$. Then
$$\mathcal G(L_G,L_{G'})=\{0\}\quad\hbox{or}\quad\mathcal G(L_G,L_{G'})=\{0,1\}$$
so all these loops are separated in genus $2$. The coefficients of $E_G^{(2)}$ with $\#A_1\le1,\ \#A_2\le2$ already suffice. The second case appears for $d=8,9,10$, and the largest families of graphs agreeing on the torus have $6,12,27$ members respectively.
\end{theorem}
\end{samepage}

\begin{proof}

The program \texttt{census.cpp} extends the graphs on $d-1$ vertices by a vertex of minimum degree. Among the vertices of that degree the new vertex must have least label after $2$ rounds of refinement by neighbor labels, allowing ties. Every graph occurs by deleting a vertex of this kind. The labels are preserved by isomorphisms and duplicates are removed by testing adjacency-preserving bijections. We obtain the following counts.
$$
\begin{array}{|l|r|r|r|r|}\hline
d&7&8&9&10\\ \hline
\hbox{graphs}&1044&12346&274668&12005168\\
\hbox{polynomials}\ F^{(1)}&1044&12021&267565&11656896\\
\hbox{polynomials shared by several graphs}&0&289&6319&313254\\
\hbox{graphs sharing their polynomial}&0&614&13422&661526\\
\hbox{largest family}&1&6&12&27\\
\hbox{polynomials}\ F^{(2)}&1044&12346&274668&12005168\\ \hline
\end{array}
$$
The size restrictions on $A_1,A_2$ are visible in the monomial, so they select coefficients of $E_G^{(2)}$. We compare all graphs afresh. For each pair of subsets the $16$ type counts are integers from $0$ to $10$. Pack them in a fixed order as the digits of a base $16$ integer $t$. Sum the same function of $t$ modulo $2^{64}$ over all allowed pairs. This is a linear test on the coefficients, so different sums certify different enumerators. With both sizes at most $1$ there are no ties through $d=8$. In every remaining tie at $d=9,10$, letting the second size go up to $2$ separates all members. This proves the separation by Theorem~\ref{gen:density}.

For the torus the program sorts by a modular linear test and compares the full arrays of coefficients inside every tie. Thus no equality is inferred from a modular coincidence. For $d\le7$ one can also use Proposition~\ref{ex:seven}.
\end{proof}

The size $2$ is necessary at $d=9$. Compare the path $P_9$ with $P_4\sqcup C_5$. For distinct marked vertices the singleton data consist of their degrees, adjacency and number of common neighbors. Both graphs have $2$ leaves and $7$ vertices of degree $2$. They have no triangles or quadrangles. Among the $8$ edges and the $7$ pairs at distance $2$, exactly $2$ of each kind meet a leaf. The remaining pairs are therefore determined by subtraction, and repeated or empty choices only use the degrees. The singleton data agree. Adding an isolated vertex gives the same phenomenon at $d=10$. The script \texttt{small\_graphs.py} checks both examples.

Here is the largest family for $d=8$. The $6$ graphs have $14$ edges each, with the same degrees $2,2,3,3,4,4,5,5$, and are as follows, with the edges written as before.
$$
\begin{array}{|c|l|}\hline
1&04,14,25,35,06,16,26,46,56,07,27,37,47,57\\
2&03,14,05,25,06,16,26,36,56,07,27,37,47,57\\
3&03,14,05,25,35,06,16,46,56,07,17,27,37,67\\
4&03,14,05,15,25,06,26,36,56,07,17,27,47,67\\
5&03,14,24,15,25,06,16,26,46,17,37,47,57,67\\
6&03,04,14,15,25,06,16,26,56,07,37,47,57,67\\ \hline
\end{array}
$$
The corresponding $6$ code loops of order $2^{25}$ have pairwise nonisomorphic algebras, they agree on all the spherical and toroidal diagrams, and any $2$ of them are separated in genus $2$. Theorem~\ref{gen:small} also shows that in the graph family a pair agreeing through genus $2$ needs at least $11$ blocks, which means order at least $2^{34}$. We do not know if $11$ blocks suffice. The parity construction uses $17$ terminals for this purpose.

\section{A fixed matrix size in arbitrary genus}

We can quantify the distinction between scalar and matrix equivalence for the examples above. Define the matrix size of a pair to be the smallest $b$ for which a unitary with entries in $M_b(\mathbb C)$ intertwines the $2$ odd products in input order.

\begin{samepage}
\begin{theorem}
For the pair constructed at each $h$ in Theorem~\ref{gen:exact} and for the pair in Proposition~\ref{ex:smallprop}, the least coefficient sizes satisfy
$$b_{\min}(A_G,A_{G'})=b_{\min}(\mathbb C[L_G],\mathbb C[L_{G'}])=2$$
where we use the orthonormal loop basis for the full algebras.
\end{theorem}
\end{samepage}

\begin{proof}
For $h\ge1$ the $2$ matchings of the parity construction differ on a $4$-cycle. For the explicit pair relabel the vertices of $G'$ by the images $(1,0,2,4,3,6,5,7)$ of $0,\ldots,7$. The symmetric difference is then $37,67,23,26$, also a $4$-cycle. Relabeling gives a signed isomorphism as in Theorem~\ref{ex:recover}.

Write the $2$ parts of the $4$-cycle as $\{i,j\},\{k,l\}$, and put $u(x)=\ell(x_i)+\ell(x_j)$ and $v(x)=\ell(x_k)+\ell(x_l)$. The difference of the $2$ multiplication exponents is bilinear, has zero diagonal after subtracting $u(x)v(y)$, and so differs from it by a symmetric alternating bilinear form. Indeed the diagonal is
$$f_G(x,x)+f_{G'}(x,x)=\big(\ell(x_i)+\ell(x_j)\big)\big(\ell(x_k)+\ell(x_l)\big)=u(x)v(x)$$
by summing over the $4$ edges. For the pair on $2$ vertices at $h=0$, the difference consists of one edge and the same diagonal identity holds with $u(x)=\ell(x_1)$ and $v(x)=\ell(x_2)$. Over the binary field the remaining alternating form is the coboundary of the quadratic polynomial given by its strict upper triangle. Rephase the basis by this polynomial. The matrices
$$Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad U_x=Z^{v(x)}X^{u(x)}$$
satisfy $U_x U_y=(-1)^{u(x)v(y)}U_{x+y}$. They give a diagonal unitary solution. Extend by the identity on the common even summand. In the orthonormal sum and difference basis both products acquire the same factor $\sqrt2$, which cancels. A scalar solution would contradict Theorem~\ref{ex:recover} in either formulation.
\end{proof}

\begin{center}
\begin{tikzpicture}[every node/.style={font=\small}]
\foreach \x/\y/\a in {0/1.45/2,0/0/7,3/1.45/3,3/0/6}{
  \node[circle,draw=ink,minimum size=6mm] (p\a) at (\x,\y) {$\a$};
}
\draw[very thick,citeblue] (p2)--(p3) (p7)--(p6);
\draw[very thick,dashed,urlgreen] (p2)--(p6) (p7)--(p3);
\node[anchor=west] at (4.0,1.25) {Parts $\{2,7\}$ and $\{3,6\}$};
\node[anchor=west] at (4.0,.65) {Difference form $u\wedge v$};
\node[anchor=west] at (4.0,.05) {Binary rank $2$};
\end{tikzpicture}
\par\smallskip
{\footnotesize The $4$ edges of the symmetric difference after relabeling. The $2$ line styles distinguish the $2$ matchings of this cycle.}
\end{center}

For any fixed $h$, this gives examples where the auxiliary dimension is already the smallest possible for distinct scalar classes but every diagram through genus $h$ fails to separate scalar classes. There is no uniform bound on the necessary genus in terms of this minimum alone.

Man\v cinska and Roberson~\cite{MR} characterize quantum isomorphism of graphs in the commuting operator model by equality of planar homomorphism counts. Cai and Young~\cite{CY} give a corresponding result for planar constraint problems. Here the vertex tensor comes from a multiplication. There is a concrete obstruction to recovering an ordinary flip from planar operations in these examples. For $h\ge1$ each graph in the construction has both an edge and a nonedge. Choose a permutation $\sigma$ of its blocks taking an edge to a nonedge and put
$$F(x,y)=f_G(x,y)+f_G(\sigma x,\sigma y)$$
which is bilinear because the one-block terms cancel. Use the translations $D_x$ of Section~\ref{ex:graph} for this $F$. The formula $Ue_x=e_{\sigma x}\otimes D_x$ defines a unitary symmetry of the odd product with matrix coefficients. It preserves $B$ since $D_x^2=(-1)^{F(x,x)}I$. On the $2$ blocks of the chosen edge take separate labels $x,y$ with selected bit one. Then
$$D_xD_y=(-1)^{F(x,y)+F(y,x)}D_yD_x=-D_yD_x$$
because $\sigma$ takes the edge to a nonedge. Every planar expression in multiplication, the pairing and its inverse intertwines the ordered tensor powers of the symmetry, by composition and juxtaposition. The ordinary flip would require $D_xD_y=D_yD_x$. Thus the commutativity needed to realize a crossing this way fails even in the pairs agreeing through genus one.

The binary rank in this calculation uses the elimination routine of \texttt{distance.py}.

\section{Descent at prime order}\label{ex:prime}

Assume $2$ finite Moufang loops have central subgroups of the same order $m$ and abelian group quotients of the same order $N$. Use the notation $\mathcal G(L,L')$ of Section~\ref{ex:spin}. We take $m>1$, since for $m=1$ every loop here is an abelian group and the contractions are determined by $N$. No simultaneous identification of the quotients or of the associators is needed.

Write $Z$ for the central subgroup, $Q=L/Z$ additively for the quotient and $s$ for a section with $s(0)=1$. Set $s(a)s(b)=c(a,b)s(a+b)$. For each character $\chi$ of $Z$ put
$$u_{\chi,a}=m^{-1}\sum_{z\in Z}\overline{\chi(z)}\,\delta_{zs(a)},\qquad u_{\chi,a}u_{\psi,b}=\mathbf 1_{\chi=\psi}\chi(c(a,b))u_{\chi,a+b}$$
where the product formula follows from character orthogonality. In a single sector use the algebra with orthonormal basis $e_a$ and product $e_a e_b=\chi(c(a,b))e_{a+b}$. Write $w_\chi(D)$ for its contraction using the intrinsic pairing of Section~\ref{ex:spin}. This pairing takes the grade-zero coefficient of a product, since nonzero translations have zero trace. The cyclic vertex is well defined by diassociativity, as $3$ lifts with grades summing to zero belong to the group generated by the first $2$ and the center.

In the full algebra the vectors $\sqrt m\,u_{\chi,a}$ are orthonormal. The product in each block acquires a factor $\sqrt m$, while the pairing stays unchanged because the unit coefficient of $u_{\chi,0}$ is $1/m$. Distinct blocks are orthogonal and annihilate each other. Thus a connected diagram with $v(D)$ vertices satisfies
$$m^{-v(D)/2}Z_L(D)=\sum_\chi w_\chi(D)$$
with $Z_L(D)$ denoting the full contraction. Normalize each diagram separately before extending linearly to formal combinations. The trivial sector contributes $N^{\#E-\#V+1}$ by the spanning tree count and cancels in comparisons.

Subdivide one edge in each of $2$ diagrams and join the new vertices by a bridge. The thickened surfaces are joined along boundary intervals, so their genera add. Summing the vertex equations on either side in $Q$ forces grade zero on the bridge, since the grades on each internal edge are opposite. The bridge then pairs the unit with itself. Each new vertex inserts the pairing along the subdivided edge, canceling one inverse pairing. This proves that the sector values multiply under the join.

The sector phases are $m$-th roots of unity. Write $m_L,m_R$ for the bracketings of multiplication, $\rho$ for reversal of $3$ inputs and $t$ for transpose with respect to the intrinsic trace pairing. The planar disk of Section~\ref{sec:recovery} realizes
$$T=m_L(m_L\rho)^t=m_Lm_R^*$$
on each sector. Indeed inversion extends to an antiunitary involution $J$ with $J(xy)=(Jy)(Jx)$, preserving each character ideal. The bilinear pairing is $\langle y,Jx\rangle$ with the scalar product linear in $y$. Thus $(m_L\rho)^t=(Jm_L\rho J^{\otimes3})^*=m_R^*$. Computing in the graded basis, $T$ is diagonal. At grade $x$ its entry is the sum of the $N^2$ ratios of left to right bracketing phases for $a+b+c=x$.

\begin{samepage}
\begin{lemma}
Let $K_\chi$ be the image of the nucleus of $L/\ker\chi$ in $Q$. Then
$$Te_x=N^2e_x\quad\Longleftrightarrow\quad x\in K_\chi$$
since the eigenvalue $N^2$ occurs exactly when all the phase ratios are $1$, that is, when all the triples of total grade $x$ associate in $L/\ker\chi$.
\end{lemma}
\end{samepage}

\begin{proof}
Fix arbitrary lifts of $a,b,x$, written with the same letters, and choose the third input as $(ab)^{-1}x$. Moufang's theorem states that an associating triple generates a group, as recalled by Dr\'apal and Vojt\v echovsk\'y~\cite{MoufangTheorem}. Since $c=(ab)^{-1}x$ and $x=(ab)c$, we have
$$\langle a,b,c\rangle=\langle a,b,x\rangle$$
in $L/\ker\chi$. Central changes of lift have no effect. This proves both directions.
\end{proof}

Take the polynomial
$$P(X)=\prod_{z\ne N^2}\frac{X-z}{N^2-z}$$
over the distinct sums $z$ of $N^2$ $m$-th roots of unity. Then $P(T)$ projects onto those nuclear grades, uniformly for both loops and all sectors. For a binary sign factor with alternating trilinear coboundary $A$ on $\mathbb F_2^n$, the factors with $z=N^2 2^{-i}$ for $1\le i\le n$ already suffice. Indeed the ratio at $a,b,c=x+a+b$ is $(-1)^{A(a,b,x)}$. Summing first over $b$ gives $N$ precisely for $a$ in the radical of $A(-,-,x)$ and zero otherwise. Thus $i$ is the rank of this contraction.

Put this projector on $2$ edges of the same-order toroidal theta of Section~\ref{ex:torus}, obtaining a formal linear combination $H$ of connected genus-one diagrams. Only the nuclear group remains. For grades $a,b$ in $K_\chi$, orient the $3$ edge labels at one vertex as $A,B,(AB)^{-1}$, with inverse labels at the other. The vertex product on the opposite side gives the central commutator phase $\beta_\chi(a,b)$ or its inverse according to convention. This is a bicharacter since the quotient is abelian and the kernel central. Consequently
$$c_\chi=w_\chi(H)=\sum_{a,b\in K_\chi}\beta_\chi(a,b) =\#K_\chi\,\#\operatorname{rad}\beta_\chi>0$$
by summing over the second grade. The positivity of this integer allows us to remove a handle in a sector whenever its weight is known.

\begin{samepage}
\begin{theorem}[Descent]
For $m$ prime, agreement descends according to
$$h\in\mathcal G(L,L')\quad\Longrightarrow\quad\{0,\ldots,h\}\subseteq\mathcal G(L,L')$$
for every integer $h\ge0$.
\end{theorem}
\end{samepage}

\begin{proof}
For prime $m$, each character $\chi\ne1$ is faithful. Thus $K_\chi$ is the image of the same nucleus, and $\beta_\chi(a,b)=1$ exactly when the lifts commute. Hence $c_\chi$ has one value $c$ on these characters for each loop. For $h>0$, comparison on the $h$-fold bridge join of $H$ gives
$$(m-1)c^h=(m-1)(c')^h$$
and hence $c=c'$ by positivity. Join an arbitrary diagram $D$ of genus $g<h$ to $h-g$ copies of $H$. After removing the trivial sector, agreement at $h$ reads
$$c^{h-g}\sum_{\chi\ne1}w_\chi(D)=(c')^{h-g}\sum_{\psi\ne1}w'_\psi(D)$$
where $\chi,\psi$ range over the respective character groups. Canceling the common positive factor proves agreement at $g$.
\end{proof}

In particular the initial interval property of graph loops holds for arbitrary Moufang loops with a central sign and abelian quotient.

\section{Prescribing the genera of agreement}\label{sec:hierarchy}

We now allow a central kernel of arbitrary dimension over a prime field. In the notation $Z_G(D)$ the index $G$ now refers to a finite group, and the product tensor is the one of its group algebra. Throughout, a diagram is a connected trivalent ribbon graph with the cyclic order used at each vertex. Its genus $g$ is that of the oriented surface obtained by thickening the graph according to these orders and capping all boundary circles. Write $v,e,F$ for the numbers of vertices, edges and caps. Thus $b=e-v+1=F-1+2g$. The same abstract graph with other cyclic orders can have different genus.

For every finite set $S$ of positive integers we will construct $2$ nonassociative Moufang loops whose contractions agree on every diagram of genus in $\{0\}\cup S$ and differ on every diagram of every other genus. We first prove a sharp result for the group factors in the construction.

\medskip
\noindent\textit{From a ribbon graph to alternating ranks.} The following classical surface count is the group algebra case of the ribbon graph formula of Mulase and Yu~\cite{MulaseYu}. For the associated group invariants see Schroeder and Tong-Viet~\cite{ST}. We include its normalization because the factor depending on the number of faces matters here.

\begin{samepage}
\begin{lemma}\label{lem:surface-flat}
For a finite group $G$ and a diagram $D$ as above we have
$$Z_G(D)=(\#G)^{F-1} \#\operatorname{Hom}(\pi_1(\Sigma_g),G)$$
where $\Sigma_g$ is the closed orientable surface of genus $g$.
\end{lemma}
\end{samepage}

\begin{proof}
The inverse metric identifies opposite half-edge labels by inversion. At a vertex the $3$ labels in cyclic order must multiply to $1$. All admissible assignments have weight one. Take the dual cell decomposition on the capped surface, orienting the boundary of each dual triangle in the order prescribed at the corresponding vertex. The conditions now say that reversing a directed edge inverts its label and that the ordered product around each triangle is $1$. This description also applies to repeated incidences of an edge in a face, since it uses boundary walks.

Root a spanning tree of the dual graph, which has $F$ vertices. For vertex labels $h_i\in G$ with the root label fixed to $1$, the change of labels
$$a'_{ij}=h_i^{-1}a_{ij}h_j,\qquad a'_{ij}a'_{jk}a'_{ki}=h_i^{-1}(a_{ij}a_{jk}a_{ki})h_i$$
preserves the face conditions. For each assignment there is a unique such change making all tree labels trivial, determined recursively along the tree. Thus every normalized assignment accounts for $(\#G)^{F-1}$ assignments. After collapsing the tree, the remaining edges generate the fundamental group with the face boundaries as relators. Normalized assignments are therefore homomorphisms, without taking conjugacy classes.
\end{proof}

Fix a prime $p$ and a primitive $p$th root $\zeta$. Let $G$ be a $p$-group with central elementary abelian derived subgroup $W=[G,G]$ and elementary abelian quotient $E=G/W$. We use additive notation on both $\mathbb F_p$-spaces. For $x,y\in E$ let $\beta(x,y)=[\widetilde x,\widetilde y]$ in $W$, using any lifts. Centrality gives independence of the lifts and makes commutators additive in each argument. Since $\beta(x,x)=0$, each $\mu\beta$ for $\mu\in W^*=\operatorname{Hom}_{\mathbb F_p}(W,\mathbb F_p)$ is alternating. Its rank is even, by successively splitting off nonsingular $2$-dimensional planes. Put
$$r_G(\mu)=\frac12\operatorname{rank}(\mu\beta),\qquad H_G(X)=\sum_{\mu\in W^*} X^{r_G(\mu)},\qquad d_G=\dim W$$
so that $H_G$ records the multiplicity of each half-rank. In terms of projective representations of $E$, the form $\mu\beta$ gives the commutation phases for the character $w\to\zeta^{\mu(w)}$ of $W$. For the symplectic description of these phases, see Zhmud'~\cite{Zh}.

\begin{samepage}
\begin{lemma}\label{lem:surface-ranks}
For every such group we have
$$\frac{Z_G(D)}{(\#G)^b}=p^{-d_G}H_G(p^{-2g})$$
on every connected diagram $D$ of genus $g$ and cycle rank $b$.
\end{lemma}
\end{samepage}

\begin{proof}
The surface presentation has $2g$ generators with a single relation, the product of the $g$ commutators. For independent uniform group elements the projected pairs $(x_i,y_i)$ are independent uniform pairs in $E$. The relation holds exactly when $\sum_{i=1}^g\beta(x_i,y_i)=0$ in $W$. For $w\in W$ we have
$${\bf1}_{w=0}=p^{-d_G}\sum_{\mu\in W^*}\zeta^{\mu(w)}$$
by cancellation for $w\ne0$. For fixed $\mu$ the mean of $\zeta^{\mu\beta(x,y)}$ over $y$ is one when $x$ is in the radical of $\mu\beta$ and zero otherwise. The mean over $x$ is consequently $p^{-2r_G(\mu)}$. Independence raises this number to the $g$th power. For $g=0$ the empty product is one. Multiplying the resulting probability by $(\#G)^{2g}$ and applying Lemma~\ref{lem:surface-flat} proves the formula.
\end{proof}

\medskip
\noindent\textit{An exact bound on the derived subgroup.} For an arbitrary finite $p$-group put $d_G=\log_p\#[G,G]$. We extend the polynomial of Lemma~\ref{lem:surface-ranks} to these groups. The relevant denominator is the order of the derived subgroup.

\begin{samepage}
\begin{lemma}\label{lem:surface-degrees}
For every finite $p$-group $G$, put
$$H_G(X)=\frac{1}{\#(G/[G,G])} \sum_{\chi\in\operatorname{Irr}(G)} \chi(1)^2 X^{\log_p \chi(1)}$$
using complex irreducible characters. This is a polynomial with integer coefficients $\ge0$, $H_G(0)=1$, $H_G(1)=p^{d_G}$, and
$$\frac{Z_G(D)}{(\#G)^b}=p^{-d_G}H_G(p^{-2g})$$
for every connected diagram of genus $g$. This polynomial agrees with the preceding definition whenever both apply.
\end{lemma}
\end{samepage}

\begin{proof}
Recall why every degree $n=\chi(1)$ divides $\#G$. For a conjugacy class $C$ with representative $c$, the class sum acts on the irreducible representation by the scalar $(\#C)\chi(c)/n$. This is an algebraic integer since it occurs as an eigenvalue of the integral matrix of the class sum in the regular representation. Character values are sums of roots of unity. By character orthogonality,
$$\frac{\#G}{n}=\sum_C \frac{(\#C)\chi(c)}{n}\, \overline{\chi(c)}$$
is a rational algebraic integer, hence an integer. Thus $n=p^j$ for some $j\ge0$.

The group $A$ of linear characters has order $\#(G/[G,G])$ and acts on $\operatorname{Irr}(G)$ by tensor product. If $A_\chi$ is the stabilizer, the orbit of $\chi$ contributes $p^{2j} X^j/\#A_\chi$ to $H_G$. Indeed, for $\lambda\in A$ we have
$$\langle \chi\overline{\chi},\lambda\rangle =\langle\chi,\lambda\chi\rangle ={\bf1}_{\lambda\in A_\chi}$$
so $\#A_\chi\le \chi(1)^2=p^{2j}$ by counting dimensions. As $\#A_\chi$ is a power of $p$, it divides $p^{2j}$. This proves integrality. The linear characters give constant term one and $\sum_\chi\chi(1)^2=\#G$ gives the value at one.

The surface evaluation follows from the character formula of Mednykh~\cite{Med}. We give the argument in our normalization. For independent uniform $x,y\in G$ and an irreducible representation $\rho$ of degree $n$ with character $\chi$, the mean of $\rho(xyx^{-1}y^{-1})$ is scalar by conjugation invariance. Averaging first over $x$ gives $\chi(y)\rho(y^{-1})/n$ by Schur's lemma. Taking traces and averaging over $y$ gives $1/n$ by orthogonality, so the scalar is $1/n^2$.

The mean of the representation of a product of $g$ independent commutators is therefore $n^{-2g}I$. Expanding the indicator of the identity as the regular character divided by $\#G$ gives
$$P\left(\prod_{i=1}^g[x_i,y_i]=1\right)=\frac{1}{\#G}\sum_\chi\chi(1)^{2-2g}=\frac{Z_G(D)}{(\#G)^b}$$
for independent uniform pairs $(x_i,y_i)$, with the last equality by Lemma~\ref{lem:surface-flat}. The $2$ polynomials agree in the setting of Lemma~\ref{lem:surface-ranks} because their values agree at infinitely many points $p^{-2g}$.
\end{proof}

\medskip
Among familiar groups, the symmetric group $S_6$ and the group $PGL_2(9)$ have the same order $720$ and the same number $11$ of irreducible characters, so they agree on the sphere and on the torus. Their character degrees are
$$1,1,5,5,5,5,9,9,10,10,16\qquad\hbox{and}\qquad 1,1,8,8,8,8,9,9,10,10,10$$
and as observed by Schroeder and Tong-Viet~\cite{ST} they differ in all genera $g\ge2$. Thus their set of agreeing genera is $\{0,1\}$.

We first record the divisibility that distinguishes odd primes.

\begin{samepage}
\begin{lemma}\label{gen:galois}
For every finite $p$-group we have $H_G(X)\in 1+(p-1)X\mathbb Z[X]$.
\end{lemma}
\end{samepage}

\begin{proof}
We need only consider odd $p$ and a group of order $p^a>1$. Choose a Galois automorphism $\theta$ of the $p^a$th cyclotomic field given by a power $\omega$ of order $p-1$ modulo $p^a$ and modulo $p$. Such a unit exists since the unit group is cyclic. It permutes the orbits of linear twists, preserving degrees and stabilizer orders. We claim the resulting action of order $p-1$ is free on the orbits of nonlinear characters.

Indeed suppose $\theta^k\chi=\lambda\chi$ with $0<k<p-1$, $\lambda$ linear and $\chi(1)>1$. In the nonabelian $p$-group $G/\ker\chi$ the derived subgroup meets the center in an element of order $p$, by the class equation. Lift this element to $z\in[G,G]$. By Schur's lemma $\chi(z)=\chi(1)\zeta$ for a primitive $p$th root $\zeta$, whereas $\lambda(z)=1$. This forces $\zeta^{\omega^k}=\zeta$, a contradiction. Thus the nonlinear orbits come in groups of $p-1$ with equal integral contributions.
\end{proof}

We can now prescribe every finite set of genera containing $0$, with an optimal bound uniform in $p$.

\begin{samepage}
\begin{theorem}\label{thm:prescribed-genera}
Let $p$ be prime and let $S$ be a finite set of positive integers, possibly empty. Among pairs of equal-order finite $p$-groups agreeing precisely in the genera $\{0\}\cup S$, we have
$$\min\max(d_{G_+},d_{G_-})=1+2\sum_{s\in S}s$$
with equality attained by $2$ groups of class $2$ having elementary abelian derived subgroups of this dimension. The exponents are $4$ for $p=2$ and $p$ for odd $p$.
\end{theorem}
\end{samepage}

\begin{proof}
\emph{Lower bound.} Let $d=\max(d_{G_+},d_{G_-})$ and form
$$P(X)=p^{d-d_{G_+}}H_{G_+}(X)-p^{d-d_{G_-}}H_{G_-}(X)$$
which vanishes at $1$ and at $p^{-2s}$ for $s\in S$ by Lemma~\ref{lem:surface-degrees}. It cannot vanish identically, since we have disagreement outside a finite set. Every coefficient is divisible by $p-1$ by Lemma~\ref{gen:galois}, including the constant term since it is a difference of powers of $p$. By Gauss's lemma the product of the pairwise coprime primitive factors $p^{2s}X-1$ divides $P/(p-1)$ over $\mathbb Z$.

Each scaled polynomial in the difference has coefficients $\ge0$ summing to $p^d$ and constant term at least $1$. As $P(1)=0$, its leading coefficient $a$ occurs in positive degree. We obtain
$$(p-1)p^{2\sum_{s\in S}s}\le |a|\le p^d-1,\qquad d\ge1+2\sum_{s\in S}s$$
also when $S$ is empty.

\emph{Construction.} Take $d=1+2\sum_{s\in S}s$, $W=\mathbb F_p^d$ and
$$Q(X)=(p-1)(X-1)\prod_{s\in S}(X-p^{2s})=\sum_i a_iX^i,\qquad a_i^\pm=\max(\pm a_i,0)$$
so the coefficients alternate in sign. Since $Q(1)=0$, we need the same number of lines in $W^*$ for both signs, namely
$$K=\frac{\sum_i a_i^\pm}{p-1}=\frac{|Q(-1)|}{2(p-1)}=\prod_{s\in S}(1+p^{2s})<\frac{p^d}{p-1}$$
where after division by $p^{d-1}$ the product is at most $\exp(1/(p^2-1))<p/(p-1)$, using $e^x\le1+2x$ for $0\le x\le1$. Thus $K\le(p^d-1)/(p-1)$, the number of available lines.

For each sign assign the integer $i$ to $a_i^\pm/(p-1)$ distinct lines, and zero to all unused lines. Write $t_\pm(\mu)$ for the integer on the line of $\mu\ne0$. Then
$$\sum_{\mu\ne0}\big(X^{t_+(\mu)}-X^{t_-(\mu)}\big)=Q(X)$$
since each line contributes $p-1$ times and the unassigned lines cancel.

Take $R$ one more than the larger of the sums of the assigned integers over the lines. For both signs use $E=\bigoplus_{j=1}^R(\mathbb F_p\oplus W)$. For the sign $\varepsilon$ list each line of $\lambda$ exactly $t_\varepsilon(\lambda)$ times and fill the remaining positions with blanks. At a labeled position use $A_j:W\to W$ with image $\ker\lambda$, for instance a projection along a vector where $\lambda$ is $1$. At a blank take the identity.

Write $x=((u_j,w_j))$ and $y=((v_j,z_j))$ in $E$. Define
$$f_\varepsilon(x,y)=\sum_{j=1}^R u_j A_j z_j,\qquad (x,a)(y,c)=(x+y,a+c+f_\varepsilon(x,y))$$
on $G_\varepsilon=E\times W$. Bilinearity gives associativity, with identity $(0,0)$ and inverse $(-x,-a+f_\varepsilon(x,x))$. The kernel $W$ is central and the commutator has second component $f_\varepsilon(x,y)-f_\varepsilon(y,x)$. A blank block realizes every member of $W$, so $[G_\varepsilon,G_\varepsilon]=W$. We have
$$(x,a)^p=\left(0,\binom p2 f_\varepsilon(x,x)\right)$$
which is the identity for odd $p$. At $p=2$ squares are central and a blank block gives a square of order $2$.

For $\mu\ne0$ the scalar commutator on a block is
$$u_j(\mu A_j)z_j-v_j(\mu A_j)w_j$$
of rank $2$ unless $\mu A_j=0$. This last case occurs exactly on positions labeled by the line of $\mu$, so $r_{G_\varepsilon}(\mu)=R-t_\varepsilon(\mu)$. With $M=\#G_+=\#G_-$, Lemma~\ref{lem:surface-ranks} gives
$$Z_{G_+}(D)-Z_{G_-}(D)=M^bp^{-d}p^{-2gR}Q(p^{2g})$$
whose vanishing gives the required genera. Diagrams exist in every genus. Use the planar theta with opposite cyclic orders in genus $0$. For $g\ge1$ triangulate a surface polygon before identifying sides and take the dual, counting incidences with multiplicity.
\end{proof}

For instance $p=3$ and $S=\{1\}$ give $Q=2(X-1)(X-9)=2X^2-20X+18$ and $W=\mathbb F_3^3$. Among the $13$ lines of functionals, one gets $2$ for the first group, and $10$ get $1$ for the second one. The $2$ groups agree on the sphere and on the torus, and differ in all the other genera. The script \texttt{odd\_primes.py} also checks examples at $p=5$.

At $p=2$ we can combine the construction with a single octonion block.

\begin{samepage}
\begin{corollary}\label{cor:strict-genera}
For every finite $S\subset\mathbb Z_{>0}$ there are $2$ nonassociative Moufang loops of the same order with the same associator map under a common labeling, for which
$$Z_{L_+}(D)=Z_{L_-}(D) \quad\Longleftrightarrow\quad g\in\{0\}\cup S$$
for every connected diagram $D$ of genus $g$. Their complex loop algebras are nonisomorphic. In particular no fixed genus bound suffices to separate these algebras as the order varies.
\end{corollary}
\end{samepage}

\begin{proof}
Let $O_{16}$ be the loop of signed octonion basis units, with the multiplication described by Baez~\cite{Baez}. Set $L_\varepsilon=O_{16}\times G_\varepsilon$ with the groups from Theorem~\ref{thm:prescribed-genera} at $p=2$. The Moufang identity holds componentwise. Nonassociativity persists on the first factor. With the convention $(xy)z=(x(yz))[x,y,z]$, we have
$$[(x,a),(y,b),(z,c)]=([x,y,z],1_{G_\varepsilon})$$
for $x,y,z\in O_{16}$ and $a,b,c\in G_\varepsilon$. Thus the associators agree under the common labeling $O_{16}\times E\times W$.

The vertex and inverse edge conditions factor, giving
$$Z_{L_\varepsilon}(D)=Z_{O_{16}}(D)Z_{G_\varepsilon}(D)$$
where the first factor is positive since the identity assignment contributes one and every summand in the loop basis is $\ge0$. The genus formula above proves the equivalence. An algebra isomorphism preserves the intrinsic trace pairing and the multiplication tensor, hence every contraction. A diagram of any genus outside $\{0\}\cup S$ excludes such an isomorphism. Taking $S=\{1,\ldots,h\}$ for arbitrary $h\ge0$ proves the last claim.
\end{proof}

The sharp dimension in Theorem~\ref{thm:prescribed-genera} concerns the derived subgroups of the group factors. The products in Corollary~\ref{cor:strict-genera} have a central kernel $\{\pm1\}\times W$ over an elementary abelian quotient. In particular their commutators include the octonion sign $-1$ and the independent subgroup $W$. They cannot be represented as extensions of an abelian group by a single central sign. These extra central directions allow gaps in the agreement set.

There is also a construction using only elements of order $1$ and $3$.

\begin{samepage}
\begin{corollary}\label{gen:exponent}
For every finite $S\subset\mathbb Z_{>0}$ there are $2$ nonassociative Moufang loops of exponent $3$ of the same order, with the same associator under a common labeling, satisfying
$$Z_{L_+}(D)=Z_{L_-}(D)\quad\Longleftrightarrow\quad g(D)\in\{0\}\cup S$$
for each connected diagram $D$.
\end{corollary}
\end{samepage}

\begin{proof}
Use the commutative loop of Zassenhaus of order $81$, published by Bol~\cite{Bol}. On $\mathbb F_3^3\times\mathbb F_3$ take
$$(x,a)(y,c)=(x+y,a+c+(x_1-y_1)(x_2y_3-x_3y_2))$$
with the extra term symmetric and zero on proportional vectors. This gives exponent $3$. Subtracting the central coordinates of the $2$ bracketings gives $\det(x,y,z)$ by expansion. Hence the loop is nonassociative, and the Moufang identity follows from $\det(x+y,z,x)=\det(x,y,z)$ by reassociation. Take its direct products with the groups of Theorem~\ref{thm:prescribed-genera} for $p=3$. The count of the common factor is positive, as in Corollary~\ref{cor:strict-genera}.
\end{proof}

\section{Gaps for composite kernels}

Return to the 2 Moufang loops with central subgroups of order $m>1$ and abelian quotients of order $N$ considered in Section~\ref{ex:prime}. With a composite kernel the characters other than the identity can have different kernels. The positive weights $c_\chi$ can therefore vary.

\begin{samepage}
\begin{theorem}
Let $c_1,\ldots,c_r$ be the distinct positive weights among the sectors indexed by $\chi\ne1$ of both loops. Then
$$\#\{h\in\mathcal G(L,L'):h\ge g\}\ge r\quad\Longrightarrow\quad g\in\mathcal G(L,L')$$
for every integer $g\ge0$.
\end{theorem}
\end{samepage}

\begin{proof}
Fix any connected diagram $D$ of genus $g$. Group the sectors indexed by $\chi\ne1$ by their weight, putting
$$u_j(L,D)=\sum_{\chi\ne 1,\ c_\chi=c_j}w_\chi(D)$$
for loop $L$, with an empty sum interpreted as zero. Choose $r$ distinct agreeing genera $h_i\ge g$. For each $i$ join $D$ to $h_i-g$ copies of $H$, using $D$ itself if $h_i=g$. Every term of the expansion has genus $h_i$. Subtract the known trivial sector contribution on each side. This yields
$$\sum_{j=1}^r c_j^{h_i-g}\big(u_j(L,D)-u_j(L',D)\big)=0\qquad (1\le i\le r)$$
with coefficient matrix $(c_j^{h_i-g})_{ij}$. This matrix is invertible by Descartes' rule of signs applied to a real polynomial with at most $r$ monomials. Thus there is agreement at $g$. In particular infinitely many agreeing genera imply agreement at every genus, and after a gap there are at most $r-1$ later agreeing genera.

\end{proof}

A large genus can also distinguish the separate sector profiles. The normalization removes the effect of adding a handle.

\begin{samepage}
\begin{theorem}[Descent from a single genus]
Let $g\ge1$. For each character $\chi\ne1$ of either loop consider the normalized profile
$$F_\chi(D)=c_\chi^{-\operatorname{genus}(D)}w_\chi(D) \qquad(\operatorname{genus}(D)\le g)$$
on all connected diagrams in this range. Within each planar profile count the distinct such profiles in the union of the $2$ lists. Let $b$ be the largest of these counts. For $r>1$ let $R$ be the smallest ratio of a larger to a smaller distinct weight $c_j$. Suppose
$$h\ge g\max(1,b-1),\qquad R^h>m-1$$
omitting the second condition for $r=1$. Agreement at genus $h$ alone implies equality of the multisets of the original sector profiles through genus $g$, and hence agreement at every genus through $g$. Uniform sufficient bounds are
$$h\ge (2m-3)g,\qquad \left(\frac{N^2}{N^2-1}\right)^h>m-1$$
with the second condition omitted for $N=1$.
\end{theorem}
\end{samepage}

\begin{proof}
For a monomial in diagram coordinates of total genus $j\le h$, bridge its factors and add $h-j$ copies of $H$. For the constant monomial use $h$ copies of $H$. Each resulting term is connected of genus $h$, so after cancellation of the trivial sector we get
$$\sum_{\chi\ne1}c_\chi^h P(F_\chi)=\sum_{\psi\ne1}(c'_\psi)^h P(F'_\psi)$$
for every polynomial $P$ made of such monomials.

Fix one of the finitely many distinct profiles $F$ in the union. For each other profile $Y$ choose a coordinate $D_Y$ distinguishing them, planar whenever their planar parts differ. Form the polynomial
$$P_F(X)=\prod_{Y\ne F}\frac{X(D_Y)-Y(D_Y)}{F(D_Y)-Y(D_Y)}$$
which is the indicator of $F$ on the union. At most $b-1$ factors cost any genus, each at most $g$. Since $h\ge g(b-1)$, applying the preceding equality to $P_F$ gives
$$\sum_{\chi\ne1,\ F_\chi=F}c_\chi^h=\sum_{\psi\ne1,\ F'_\psi=F}(c'_\psi)^h$$
for each profile separately.

Cancel matched characters of the same weight there. If any remain, take the largest remaining weight $c$. For $r>1$ the opposite side has at most $m-1$ terms of weight at most $c/R$. Equality would force
$$c^h\le(m-1)\left(\frac cR\right)^h<c^h$$
by the bound on $R^h$. For $r=1$ the opposite side is zero, again impossible. This matches the pairs $(F_\chi,c_\chi)$ with multiplicities and restores all $w_\chi$ in the range. Finally $b\le 2m-2$ and the $c_j$ are integers in $[1,N^2]$, giving the uniform bounds.
\end{proof}

For a family of groups we can sharpen the count by comparing the weight multiplicities directly. Consider the groups of class $2$ in Section~\ref{sec:hierarchy}, with elementary binary derived subgroup of order $m$ and elementary binary quotient of order $N$. Let $r_*$ count the weights whose multiplicities differ between the groups. If $r_*>0$, at most $r_*-2$ positive genera can agree, and every finite set of that cardinality occurs for some such pair. Indeed every grade is nuclear, and a commutator of rank $2i$ gives weight $N^2 4^{-i}$. By Lemma~\ref{lem:surface-ranks} we have
$$g\in\mathcal G(G_+,G_-)\quad\Longleftrightarrow\quad (H_{G_+}-H_{G_-})(4^{-g})=0$$
since the derived subgroups have the same order. This difference has $r_*$ nonzero coefficients and already vanishes at one, so Descartes' rule gives the bound. For any finite set $S$ of positive genera the construction in Theorem~\ref{thm:prescribed-genera} gives, up to reversal of coefficients and multiplication by a monomial, the polynomial
$$(X-1)\prod_{s\in S}(X-4^s)$$
whose coefficients alternate strictly, giving $r_*=\#S+2$ and equality.

The question here is agreement on every connected diagram of a given genus. An individual diagram may give equality for other reasons. By Theorem~\ref{gen:exact} all the initial intervals are realized by code loops with center and nucleus of order $2$. The optimal orders are not known. For graph loops the cutoff $0$ needs $2$ blocks, the cutoff $1$ needs $8$ blocks, and the cutoff $2$ needs at least $11$ blocks by Theorem~\ref{gen:small}. Is there a construction where the number of blocks is polynomial in the number $4^h$ of spins?

\section{Computational checks}

The programs are available on the authors' GitHub pages. With Python 3.11 or later, NumPy and assertions enabled, run \texttt{python3 -B check.py} from the folder containing the programs. Use one BLAS thread and compare the output with \texttt{verified.txt}. The default run uses the CPU and the recorded GPU results. With CuPy and a compatible NVIDIA device, the option \texttt{-{}-cuda} repeats the GPU calculation.

The script \texttt{paper\_checks.py} tests the identities for $f_0,T,S$ and compares direct flow sums with the spin formula in genera $1,2$. It uses \texttt{ribbon.py} for the cyclic graphs and \texttt{genus\_density.py} for their periods. In genus $2$, the $260$ sampled activities span dimension $16$ and their symmetric squares span dimension $136$, by elimination modulo $2147483629$. The script \texttt{crossing.py} checks the cubic crossing identity over the integers and compares the ladder calculations with toroidal diagrams.

The programs \texttt{exact\_cutoff.py} and \texttt{explicit\_subset.py} test the determinant expansion and the chosen sets of spins for $h=1,2,3$. The leading term for the explicit choice at $h=1$ is checked modulo powers of $1000003$. The program \texttt{homomorphism\_polynomials.py} tests general interactions for $m=4,5,6$ and checks the quadratic form for the $6$-vertex diagram. The program \texttt{odd\_primes.py} constructs the commutator forms for $p=3,5$ and compares their ranks with the prescribed values.

The torus block counts use \texttt{torus\_blocks.py}. The driver imports the binary rank routine from \texttt{distance.py} to check the difference of the $2$ graph masks. The script \texttt{small\_graphs.py} supplies the independent graph enumeration through $7$ vertices and checks the printed examples.

For the full census, compile \texttt{census.cpp} separately with a C++17 compiler. Run \texttt{g++ -O3 -std=c++17 census.cpp -o census} and then \texttt{./census 10}. Compare the output with \texttt{census.txt}. The last columns count graphs tied after each restricted comparison. The tables of integers in the program use unsigned arithmetic modulo $2^{64}$ only to certify differences.

The CPU verifier \texttt{genus.py} enumerates the genus-one polynomial and computes the $2$ larger spin sums by variable elimination with arbitrary-precision integers. In \texttt{cuda\_genus.py} a separate reduction uses the fact that vertices $6$ and $7$ are nonadjacent. For each, summing its spin multiplies the weight by the character transform of the activity evaluated at the binary sum of the neighbor spins. This uses $J_{i,j}J_{i,k}=J_{i,j+k}$, which the code tests. After division of all activities by $16$, the eighth power of the sum of their absolute values is below $2^{63}$. It bounds every partial sum in the signed $64$-bit kernel. We restore $16^8$ in Python integers. The $2$ evaluations over $2\cdot16^6$ remaining assignments on a GeForce RTX 3050 agree with the CPU values. The implementations share the local weights and interaction table.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}